\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{mainresult}{Main theorem}
\allowdisplaybreaks[2]

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Optimal Marginal Order for Learning Two-Body Hamiltonians from Stationary States},pdfsubject={Correlation order, stationary completion and minimal preparations},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Optimal Marginal Order for Learning\\[.15em] Two-Body Hamiltonians from Stationary States}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
What is the smallest marginal order that determines a two-body
Hamiltonian from a single stationary state? We allow arbitrary
energy populations and let different candidates use different
stationary completions of the measured marginals. For a generic
Hamiltonian on $N\ge3$ qubits with all pairs allowed and a
conditionally generic positive definite stationary state, the
minimum order for recovery up to a real factor is four if
$N\ge15$ and $N\equiv0,3\pmod4$, and three otherwise.
At eleven and fifteen qubits the linear stationarity equations
both have a two-dimensional kernel. At eleven qubits only one
direction admits a completion. At fifteen an interval of directions
admits positive definite completions. Whenever order four is
necessary, the first state's triples can instead be supplemented
by all pairs incident to one prescribed site in a second generic
stationary state of the same Hamiltonian. We also prove three-site
recovery on every known qubit tree with at least three vertices
and a sharp four-preparation threshold for pair data on open
chains of at least eight qubits with a known nonzero endpoint field.
\end{abstract}

\section{Introduction}

Consider four qubits in a stationary state of an unknown two-body
Hamiltonian. The four three-qubit marginals specify 174 of the
255 nonconstant Pauli expectations. The remaining 81 involve all
four qubits. In the usual linear test of stationarity, the 66
Hamiltonian coefficients obey a system of generic rank 64. After
removing the overall scale, a one-parameter family of candidates
remains. Can the 81 missing expectations accommodate this freedom?

In fact, generically only one direction works, and it also determines
all 81 missing expectations (Theorem~\ref{thm:four-lift}).
The same two-dimensional linear kernel occurs at fifteen qubits,
where the unobserved correlations can accommodate a continuous
family. To distinguish these outcomes, one must ask which candidates
admit a \emph{stationary completion}.

We take the tensor factors and local coordinates as given.
An order-$k$ table $y$ contains all marginals on at most $k$
sites, including nonadjacent sites. Write $\mathcal M_k$ for the
map taking a state to that table and $L$ for the real space of
traceless one- and two-body Hamiltonians. The feasible directions are
\[
 \mathcal F_k(y)=\big\{\R K:\ 0\ne K\in L,\ \exists\,\sigma\succeq0,\
 \Tr\sigma=1,\ [K,\sigma]=0,\ \mathcal M_k(\sigma)=y\big\}.
\]
A different $K$ can use a different $\sigma$. We impose no
functional relation between energies and populations. Stationarity
is unchanged by an additive scalar or a nonzero real rescaling,
so the line $\R H$ is the natural target. One preparation supplies
one exact table and can require many copies of the same state.

\newpage
\begin{mainresult}[Optimal order for one stationary state]
Consider all traceless one- and two-qubit terms on $N\ge3$ sites,
with no restriction on the pairs. Choose a generic Hamiltonian
$H$ and then a generic positive definite trace-one state in its
commutant. The smallest $k$ for which the marginals on at most
$k$ sites determine the line $\R H$ among all nonzero candidates
and all their stationary completions is
\[
 k_{\min}(N)=
 \begin{cases}
 4,& N\ge15\ \text{and}\ N\equiv0,3\pmod4,\\
 3,& \text{otherwise}.
 \end{cases}
\]
At order $k_{\min}(N)-1$, arbitrarily close nonproportional
Hamiltonians admit positive definite stationary completions with
exactly the same data.
\end{mainresult}

Genericity here excludes proper algebraic subsets, first in $H$
and then in the populations for that $H$ (Section~\ref{sec:model}).
The uniqueness conclusion also excludes exceptional competitors,
including those with degenerate spectra or singular state completions.

\paragraph{Why the order changes.}
Let $P_a$ range over the $m_N=3N+9\binom N2$ Pauli words of
weights one and two. The triple table gives every entry of
\[
 M(y)_{ab}=\langle i[P_a,P_b]\rangle_y .
\]
Stationarity places the coefficient vector of $H$ in the kernel.
Since $M(y)$ is real skew-symmetric, its rank is even.
Theorem~\ref{thm:parity} proves that generically the kernel has the
smallest dimension this permits. For $N\equiv1,2\pmod4$ the
kernel itself gives the answer. For $N\equiv0,3\pmod4$ it leaves
a projective line of candidates.

\begin{table}[htbp]
\centering\small
\caption{One stationary state in the full two-body qubit model.
The third column describes the directions compatible with the
triple table. Under the genericity assumptions of the main theorem,
pair data alone fail locally at every listed size.}\label{tab:results}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lclc@{}}
\toprule
Number of qubits & $\dim\ker M$ & Feasible directions & Optimal order\\
\midrule
$N\equiv1,2\pmod4$, $N\ge5$ & 1 & One & 3\\
$N=3,4$ & 2 & One & 3\\
$N=7,8,11,12$ & 2 & One & 3\\
$N\equiv0,3\pmod4$, $N\ge15$ & 2 & At least an interval & 4\\
\bottomrule
\end{tabular}
\end{table}

At three qubits the full state is observed. At four, an enlarged
linear system incorporates the missing coordinates (Theorem~\ref{thm:four-lift}).
For seven, eight, eleven and twelve qubits we exclude degeneracies
on the entire candidate line. Each compatible candidate supplies
a line through $y$ in the image with unrestricted real populations.
The tangent space at $y$ excludes even distant alternatives
(Theorems~\ref{thm:single-local} and~\ref{thm:eleven}).
For $N\ge15$ the map from populations to triple tables attains the
maximum rank allowed by the commutators. We prove this by coupling
blocks of five to seven qubits through second order
(Theorem~\ref{thm:triple-saturation}). When $m_N$ is even,
every nearby direction in the kernel then has a physical completion.
This last obstruction holds for \emph{every} positive definite
stationary state at a generic $H$. Sufficiency at order four still
requires a generic state.

\paragraph{What extra measurements buy.}
In the cases requiring order four, keep the triple table and prepare
a second stationary state of the same Hamiltonian with independently
variable populations. Pair marginals of this state incident to any
one prescribed site suffice generically. In fact they supply a
single prescribed commutator row that removes the extra direction.
A row can involve several expectation values. Even finitely many
additional single-site tables cannot do this
(Corollary~\ref{cor:star}).

\paragraph{Interaction graphs and controls.}
Triples suffice on
every known qubit tree with at least three vertices
(Theorem~\ref{thm:tree}). With a static control, the required
data depend on how many states can be prepared.
\begin{itemize}
\item On a connected graph of $N\ge2$ sites of arbitrary finite
dimensions $d_i\ge2$, fix any nonzero traceless field at one site. One triple table before
and one after the change generically determine the Hamiltonian
and field up to a common real factor, even if the fit is given
neither the graph nor the changed site. A signed nonzero calibration
fixes the factor (Theorem~\ref{thm:A}). For the full qubit model
with $N\ge7$, two pair tables fail even with the field known
(Theorem~\ref{thm:B}).
\item On a known open chain of $N\ge8$ qubits, with a known nonzero
endpoint field, four preparations distributed over both settings
suffice using adjacent pairs. Three preparations fail even with
all pairs supplied (Theorem~\ref{thm:D}). The lower bound uses
a local characterization of positive stationary completions
(Theorem~\ref{thm:C}).
\end{itemize}

\paragraph{Guide to the proofs.}
The classification uses the pair obstruction in
Corollary~\ref{cor:single-lower}, the small rank and population
lemmas in Section~\ref{sec:single-cert}, and
Sections~\ref{sec:parity} and~\ref{sec:triple-saturation}.
Sections~\ref{sec:two-settings}--\ref{sec:four-chain} develop the
controlled results. Proposition~\ref{prop:small-jacobian} treats
local identifiability at smaller sizes. Several proofs use
computer-assisted rank witnesses. The two accompanying programs
give exact finite-field checks. The results concern identifiability
from noiseless tables. They give no uniform sample bound.

\subsection{Relation to earlier work}

\paragraph{Stationary constraints and marginal order.}
Bairey, Arad and Lindner \cite{BAL} derive linear equations by
testing stationarity against local observables. They discuss
three-site measurements for a two-body chain, long-range
interactions, and how several stationary states can lower the
measurement order. Their discussion preceding Eq.~(14) mentions
five states in one dimension and Fig.~3 reports results for
multiple Gibbs states. Our four-preparation threshold concerns
a different experiment with a known nonzero endpoint field. Its necessity
follows from positive completions, which a count of test rows alone
cannot establish.

Zhou and Zhou \cite{ZZ,ZZD} study recoverability as a function of
the Hamiltonian model, chain length, state rank and degeneracies
of the mixing weights. Their nearest-neighbor examples use the
terms of the Hamiltonian as probes. The converse argument relating
operator equations to eigenstate information in
\cite[Eqs.~(23)--(25) of the preprint]{ZZ} uses arbitrary probes.
Here the available marginals stop at a fixed order. Neither the
higher-order readings nor the unseen eigenvectors of a completion
are required to agree between candidates.

\paragraph{Three distinct matrices.}
Qi and Ranard \cite{Qi} use covariance to reconstruct a Hamiltonian
from a single eigenstate and distinguish two extensions to mixed
states. With a complete orthonormal operator basis of probes, the
Gram matrix of the stationarity equations is proportional to the
Hilbert--Schmidt Gram matrix of $i[\rho,P_a]$
\cite[Appendix~E]{BAL}. Restricting the probes to the search
space gives the square matrix $M$ above, as in
\cite[Eq.~(2)]{EHF}. Its Gram matrix $M^{\mathsf T}M$ must be
distinguished from the symmetrized covariance in
\cite[Eq.~(4)]{EHF}. Indeed, for $\rho>0$ and any nonzero
traceless Hermitian $X$ the covariance quadratic form is
\[
 \Tr\rho\big(X-\Tr(\rho X)I\big)^2>0 ,
\]
whereas $M^{\mathsf T}M$ annihilates $H$ at stationarity.
In particular, the generic one-dimensional-kernel discussion
following that equation needs a qualification for the square test
in this model. At even $m_N$ its nullity is at least two for
every stationary state of a nonzero $H$. Our question is which
directions in this kernel admit stationary completions.

\paragraph{Controls.}
Evans, Harper and Flammia \cite[Sec.~II.C]{EHF} include unknown
controls in stacked equations. For unrestricted controls the
replacement
\[
 (H,V)\longmapsto\big(aH,b(H+V)-aH\big),\qquad ab\ne0 ,
\]
preserves every stationary state at both settings. Our matrix
\eqref{eq:basic} restricts their control columns to sums of
single-site operators. Theorem~\ref{thm:A} proves the resulting
rank for each fixed nonzero field supported on one site, with
the generic set of Hamiltonians allowed to depend on the field.

\paragraph{The spectral derivative.}
At a simple $H$ with eigenvectors $v_j$, the derivative of the
ordered spectrum sends $X$ to $(\langle v_j,Xv_j\rangle)_j$.
Its transpose sends a population change to the corresponding
changes in expectation values. Cotler, Penington and Ranard
\cite[Secs.~4--5]{CPR} use the infinitesimal inverse spectral
problem and include ten-qubit computations for the full model and
for a nearest-neighbor Hamiltonian tested against all pairs.
A normalized Gram matrix of energy diagonals also appears in the
spectral fitting problem of Loizeau, Morone and Sels
\cite[Eq.~(8)]{LMS}. Lemma~\ref{lem:diag-saturation} gives
an exact rank for every $N\ge8$ even for a true Hamiltonian
supported on a path and tests on all pairs. The transpose
relation converts that rank into local solvability for positive
populations. No spectral data are measured.

\paragraph{Thermal assumptions.}
If every candidate is required to obey the Gibbs law at a known
$\beta\ne0$, pair data already suffice in the full two-body model.
For $\rho_X=e^{-\beta X}/\Tr e^{-\beta X}$, equality of those data
gives
\[
 D(\rho_H\Vert\rho_K)+D(\rho_K\Vert\rho_H)
 =\beta\Tr\big((\rho_H-\rho_K)(K-H)\big)=0 ,
\]
where $D$ is quantum relative entropy. Thus $\rho_H=\rho_K$ and
taking logarithms gives $H=K$ in the traceless convention.
Learning from thermal samples has its own quantitative theory
\cite{HKT,BLMT,Berg,Yang,KGP}. Here a thermal state is allowed but
all stationary completions compete. A generic assertion for free
populations need not restrict to a prescribed Gibbs family.

\paragraph{Relation to the Relational Dynamics project.}
The author's \emph{Relational Dynamics} monograph
\cite[Theorem~3.5 and Problem~A.24]{RD} gives the four-site upper
bound and asks for the optimal order. We settle the order question
in the full qubit model. The proofs here are self-contained with
respect to that monograph and the related manuscripts.
Companion papers recover tensor factors from paired preparations
\cite{Hidden} and study prediction with hidden coordinates and
Gibbs data \cite{Prediction}. A known chain with one polarization
per setting admits a shorter inverse \cite{Distance}. That
restriction ties the populations together. Here the site
coordinates are given and the energy populations may vary freely. The distinction in
\cite[Secs.~81--82]{QR} between a conserved observable and a
generator matters for the two-setting experiment. The control
must change the generator itself, in fixed site coordinates.

\section{Model and data}\label{sec:model}

Let $\mathcal H=\bigotimes_{i=1}^N\C^{d_i}$, $d_i\ge2$, in fixed
laboratory coordinates. We use angular-frequency units. Removing
a scalar from a Hamiltonian does not affect density-matrix dynamics,
so work with traceless Hermitian matrices. Let $U$ be the real span
of all one-site terms and $L_G$ the span of $U$ and products of two
traceless factors across edges of $G$. Write $L$ for the complete
graph space. With $u_i=d_i^2-1$,
\[
 u=\dim U=\sum_i u_i,\qquad
 h_G=\dim L_G=u+\sum_{\{i,j\}\in E(G)}u_i u_j,\qquad
 m=\dim L=u+\sum_{i<j}u_i u_j .
\]
Terms of smaller support are included in every marginal table.
We specify separately when only edge pairs are needed. A
three-site marginal can involve sites far apart on the graph.

Let $P_1,\ldots,P_m$ be an orthonormal Hermitian product basis of
$L$ for normalized trace, with the one-site words first. We identify
coefficient vectors and operators. Write $J:\R^u\to\R^m$ for the
coordinate inclusion of $U$. In the two-setting experiment,
\begin{equation}\label{eq:basic}
 X_s=H+sV,\quad [X_s,\rho_s]=0,\quad s=0,1,\qquad
 (M_s)_{ab}=\Tr\rho_s\,i[P_a,P_b],\qquad
 T=\begin{pmatrix}M_0&0\\ M_1&M_1J\end{pmatrix}.
\end{equation}
The control $V$ is traceless and is added without changing the
coordinates of the sites. A calibration is a specified real linear
functional evaluated on $V$ in physical units. An example is the
change of an energy difference between two fixed reference states,
with the energy-to-frequency conversion supplied. A single-state
experiment only uses the baseline and seeks the line $\R H$ among
nonzero traceless candidates. A candidate is feasible if the
observed marginals have a common density-matrix completion per
table, stationary for the corresponding candidate generator.
This definition permits a different completion for every candidate.

Genericity excludes the zero set of a nonzero real polynomial
in the indicated affine coordinates, or a finite union of such
sets. First fix offsets as specified. Then choose generic $H$,
and finally choose conditionally generic trace-one states from
the separate Hermitian commutants, restricted to positive definite
matrices. We give polynomial coordinates below. Independent
populations mean that the population vectors are free to vary
separately. No probability measure on these parameters is needed.
A local uniqueness assertion restricts the candidate Hamiltonian
to a neighborhood of the truth, or the candidate line to a
projective neighborhood. Unless qualified, uniqueness is global.

\section{Two stationary states and one local change}\label{sec:two-settings}

For an operator $A$ write $\operatorname{ad}_A B=[A,B]$.
We identify coefficient vectors with their operators. In particular,
$\ker T$ consists of pairs $(K,W)\in L\oplus U$ satisfying
\begin{equation}\label{eq:A-test}
 P_{\le 2}[K+sW,\rho_s]=0\qquad (s=0,1),
\end{equation}
where $P_{\le 2}$ is the Hilbert--Schmidt projection onto the
complex span of $I$ and $L$. Indeed the scalar coordinate vanishes
and the other coordinates follow from cyclicity of the trace.
An overlapping pair of terms in $L$ involves at most three sites.
Disjoint terms commute. Thus the tests in \eqref{eq:A-test}
require only marginals on at most three sites.

\begin{theorem}[A. One local change on a connected graph]\label{thm:A}
Fix a connected simple graph $G$ on $N\ge2$ sites of arbitrary finite
dimensions $d_i\ge2$. Fix any vertex $r$ and any nonzero traceless
Hermitian field $V$ supported on $r$. There is a nonempty
Zariski-open set $\mathcal U_{G,r,V}\subseteq L_G$ such that for
every $H\in\mathcal U_{G,r,V}$ both $X_s=H+sV$ have simple
spectrum and, for conditionally generic positive definite trace-one
states $\rho_s$ in their respective commutants, we have
\begin{equation}\label{eq:A-rank}
 \ker T=\R(H,V),\qquad
 \rank T=\dim L+\dim U-1 .
\end{equation}
The fit permits all pairs of sites for $K$ and arbitrary sums of
one-site fields for $W$. Thus neither the graph nor the location
and axis of the field need be supplied to the fit.
\end{theorem}

In particular, among nonzero pairs, every stationary completion of
the measured data gives the same real line. One signed linear reading
$\ell(V)=b\ne0$ selects $(H,V)$ by multiplying any nonzero kernel
pair $(K,W)$ by $b/\ell(W)$. With the full field known, the difference
of any two solutions for the Hamiltonian gives a kernel pair with
zero second component and hence vanishes. Without a calibration,
$(aH,aV)$ preserves the full data for every nonzero real $a$.
The exceptional set of $H$ may depend on the fixed $V$.
Simple spectra alone do not suffice. For example, on two qubits take
$H=Z_1+3Z_2+\tfrac14 Z_1Z_2$ and $V=Z_1$. Both spectra are simple,
so both stationary states are diagonal in the same basis.
Every diagonal $K\in L$ and diagonal $W\in U$ then satisfy the
tests. These pairs already span a five-dimensional subspace.

\subsection{Genericity and a first-order test}

On a space of dimension $d$ put $\tau_d=\Tr/d$ and use
\begin{equation}\label{eq:A-polynomial}
 R(X,a)=I/d+\sum_{j=1}^{d-1}a_j\big(X^j-\tau_d(X^j)I\big),
 \qquad a\in\R^{d-1}.
\end{equation}
For simple $X$, polynomial interpolation on the $d$ eigenvalues
identifies this parameter space affinely with the trace-one
Hermitian part of the commutant. Positive definiteness holds on
an open neighborhood of $a=0$. Substituting
$\rho_s=R(X_s,a_s)$ into $T$ makes every minor polynomial in
$H,a_0,a_1$. Stationarity gives the nonzero kernel pair $(H,V)$,
so it suffices to exhibit one full-rank minor of the size in
\eqref{eq:A-rank}. At least one coefficient of that minor as a
polynomial in $a_0,a_1$ is then a nonzero polynomial in $H$.
Exclude its zero set and the zeros of the two spectral discriminants.
For every remaining $H$ the minor vanishes only on a proper algebraic
subset of the state parameters. The discriminants can be made
simultaneously nonzero by using one-site diagonal fields with distinct
energy sums and scaling their common magnitude beyond the perturbation
by $V$.

We will verify finitely many nonvanishing conditions at different
parameter values. In real affine coordinates their product is still
a nonzero polynomial, so they hold jointly somewhere in every
nonempty Euclidean open set. For a rational condition we include
nonvanishing of the denominators and clear them. We use squared
moduli for complex minors.

\begin{lemma}\label{lem:A-lift}
Let $T(t)$ be a differentiable family of linear maps between fixed
finite-dimensional real spaces, with a differentiable nonzero kernel
vector $x(t)$. Suppose
\[
 y\in\ker T(0),\quad T'(0)y\in\operatorname{ran}T(0)
 \quad\Longrightarrow\quad y\in\R x(0).
\]
Then $\ker T(t)=\R x(t)$ for all sufficiently small nonzero $t$.
\end{lemma}
\begin{proof}
Otherwise, along some $t_n\to0$, $t_n\ne0$, take unit kernel
vectors $y_n\perp x(t_n)$ converging along a subsequence to $y$.
Then $y\in\ker T(0)$ and $y\perp x(0)$. Project
$T(t_n)y_n=0$ onto $\operatorname{ran}T(0)^\perp$, divide by $t_n$
and pass to the limit. This gives $T'(0)y\in\operatorname{ran}T(0)$,
contradicting $\norm y=1$.
\end{proof}

Equivalently, test whether $y$ admits a correction $y'$ satisfying
$T'(0)y+T(0)y'=0$. Since the true vector always admits the correction
$x'(0)$, one may subtract any multiple of the true vector in this
test. The parameter $t$ below is a coupling used to construct a
witness. The reconstruction requires no derivative data.

\subsection{The two-site witness}

Take the first site to be $r$ and write $V_r$ for the local matrix.
Choose traceless Hermitian $A$ such that $A,A+V_r$ are simple and
have only scalars in their common commutant. Indeed there is a basis
in which every off-diagonal entry of $V_r$ is nonzero. For each
specified entry, the sum and difference of two orthonormal
eigenvectors with different eigenvalues, suitably normalized,
witness its nonvanishing. Each entry is real analytic in the unitary
basis change on a connected group, so the finitely many nonvanishing
sets have dense open intersection. In this basis take $A$ diagonal
with large distinct gaps. A diagonal matrix commuting with $V_r$
is then scalar.

Choose a complex first-site matrix $F$ with $\Tr F=0$,
$\Tr F^2\ne0$ and scalar Hermitian commutant. For instance take a
simple traceless real diagonal matrix plus $i\epsilon$ times the
adjacency matrix of a path through its basis vectors. For small
$\epsilon>0$ the trace of the square is nonzero. Any Hermitian
matrix commuting with $F$ commutes with $F^*$ and hence with both
the diagonal and path matrices.

On the second site, of dimension $d$, take traceless
$E=\operatorname{diag}(e_1,\ldots,e_d)$ with large increasing
level spacings in the sense that $e_{i+1}-e_i$ is uniformly large.
Write $E_{ij}=|i\rangle\langle j|$ and set
\[
 H(t)=A\otimes I+I\otimes E+
 t\sum_{i=1}^{d-1}(F\otimes E_{i,i+1}+F^*\otimes E_{i+1,i}).
\]
For both settings $X_s(t)=H(t)+sV$ is simple at $t=0$ and remains
so nearby. Use $\rho_s(t)=(I+\epsilon_s X_s(t))/(d_rd)$ with
small fixed nonzero real $\epsilon_s$. These states are positive
definite for small $t$. Here \eqref{eq:A-test} is equivalent to
$[K+sW,X_s(t)]=0$ since all matrix coordinates are tested and each
commutator has only a fixed nonzero factor relative to the state
commutator.

At $t=0$ the disjoint block spectra force $K$ and $K+W$ to be
block diagonal in the second-site basis. The first-site part of
$W$ is common to all blocks. Differences of two blocks of $K$
therefore commute with both $A$ and $A+V_r$ and are scalar.
Consequently
\[
 K=B\otimes I+I\otimes\operatorname{diag} c,\qquad
 W=C\otimes I+I\otimes\operatorname{diag} f,
\]
with traceless parts, $[A,B]=0$ and $[A+V_r,B+C]=0$.
Suppose there is a first-order correction $(K',W')$. For an adjacent
pair $j=i+1$ set $z=e_i-e_j$, $Q=K'_{ij}$, $W'_{ij}=wI$,
$\Delta c=c_i-c_j$, $\Delta f=f_i-f_j$. The two corrected
commutators on the $ij$ block give
\begin{align}
 (z+\operatorname{ad}_A)Q&=[B,F]+\Delta c\,F,\notag\\
 (z+\operatorname{ad}_{A+V_r})(Q+wI)&=[B+C,F]+(\Delta c+\Delta f)F.
 \label{eq:A-base}
\end{align}
Subtract and take the trace. Since $\Tr F=0$ and $z\ne0$, $w=0$.
For this edge alone subtract $(\Delta c/z)(A,V_r,F,z)$ from
$(B,C,Q,\Delta c)$. This leaves the constraints and
\eqref{eq:A-base} valid, with $\Delta c=0$.

On the real space of triples $(B,C,f_*)$ with $B,C$ traceless
Hermitian, $[A,B]=[A+V_r,B+C]=0$ and $f_*\in\R$, the map
$(B,C,f_*)\mapsto[C,F]+f_* F$ is injective. For a zero image,
multiplying by $F$ and taking the trace first gives $f_*=0$.
The choice of $F$ then gives $C=0$ and the common commutant gives
$B=0$. Use the Hilbert--Schmidt norm on matrices and the induced
Euclidean product norm on triples. For some $\delta>0$ the modified
variables satisfy
\begin{align*}
 \delta\norm{(B,C,\Delta f)}
 &\le\norm{[C,F]+\Delta f F}
 =\norm{[V_r,Q]}\\
 &\le\frac{4\norm{V_r}_\infty\norm F_\infty}
 {|z|-2\norm A_\infty}\norm B.
\end{align*}
The last bound follows by inverting the first line of
\eqref{eq:A-base} with $\Delta c=0$. For large enough spacings
the modified triple must vanish. In the original variables
$C=(\Delta c/z)V_r$ on every edge, so all these ratios agree.
It follows from connectedness of the level path and the trace
constraints that $(K,W)$ is proportional to $(H(0),V)$.
Lemma~\ref{lem:A-lift} proves the two-site case.

\subsection{Adding a vertex}

Grow a spanning tree from $r$ and suppose the result holds on
the old connected system. Use $X_s=H+sV$ and $\rho_s$ for the
old generators and states. Let $k$ be the parent of the new site
of dimension $d$. Choose traceless $E=\operatorname{diag}(e_i)$
with distinct real entries and a probability matrix
$p=\operatorname{diag}(p_i)$ with distinct positive entries. For a
traceless Hermitian field $D_k$ on $k$ define
\begin{equation}\label{eq:A-new}
 \mathcal X_s(t)=X_s\otimes I+I\otimes E+
 t D_k\otimes\sum_{i=1}^{d-1}(E_{i,i+1}+E_{i+1,i}).
\end{equation}
Other allowed new bonds may vanish at this witness. Require both
$\mathcal X_s(0)$ to have simple spectrum. This excludes all
cross-block resonances. By interpolation choose real polynomials
$q_s$ with $q_s(\mathcal X_s(0))=\rho_s\otimes p$ and set
\[
 \sigma_s(t)=
 \frac{q_s(\mathcal X_s(t))}{\Tr q_s(\mathcal X_s(t))}.
\]
This gives analytic stationary states that are positive definite
for small $t$.

Let $\mathcal U=\C I+U_{\C}$ on the old system, and $\Pi$ the
orthogonal projection onto $\mathcal U$ in the complex
Hilbert--Schmidt space. In addition to \eqref{eq:A-rank} on the old
system we require the following conditions.
\begin{enumerate}
\item At each old site the two one-site marginals of $\rho_0,\rho_1$
have only scalars in their common commutant.
\item For $i\ne j$ the two maps on $\mathcal U$
\begin{equation}\label{eq:A-L}
 L_{s,ij}B=\Pi(p_j B\rho_s-p_i\rho_s B)
\end{equation}
are invertible.
\item For $j=i+1$ and $z=e_i-e_j$, the following two vectors, indexed
by $s=0,1$, are linearly independent over $\C$ modulo $\C I$,
\begin{equation}\label{eq:A-R}
 R_{s,ij}=L_{s,ij}^{-1}\Pi(z+\operatorname{ad}_{X_s})^{-1}
       (p_j D_k\rho_s-p_i\rho_s D_k).
\end{equation}
\end{enumerate}
We first deduce the rank conclusion under these assumptions, then
prove that they hold simultaneously at some witness.

\paragraph{Zeroth order.}
Write $(K,W)$ for a kernel pair of the enlarged problem at zero.
In the new site's block coordinates, for $i\ne j$ we have
$K_{ij}=B\in\mathcal U$ and $W_{ij}=wI$ by the support restrictions.
Tests of an old scalar or one-site operator tensored with a new
matrix unit recover the projection of the block onto $\mathcal U$.
Here complex linear combinations of the Hermitian tests are allowed.
The two equations are
$L_{0,ij}B=0$ and $L_{1,ij}(B+wI)=0$.
Thus all off-diagonal blocks vanish.

Write the diagonal blocks as $K_i$ and $W_{\rm old}+f_iI$.
Test old one-site operators times $E_{ii}$, divide by $p_i$, and
subtract the equation for $j$. This gives
$\Pi[K_i-K_j,\rho_s]=0$ for both settings. The difference
$K_i-K_j$ belongs to $\mathcal U$, since an old two-site term is
common to all blocks. Its traceless component on any old site
therefore commutes with that site's two marginals. Indeed partial
trace over the other sites kills commutators with terms on those
other sites. By the first condition $K_i-K_j$ is scalar.
Testing all old terms of weight at most two tensored with the
new identity now gives an old kernel pair consisting of the
traceless part of $\sum_i p_i K_i$ and $W_{\rm old}$.
By induction this pair is $(aH,aV)$. Subtracting $a$ times the
true pair in the enlarged system leaves only
\begin{equation}\label{eq:A-survivors}
 K=I\otimes\operatorname{diag} c,\qquad
 W=I\otimes\operatorname{diag} f,\qquad
 \sum_i c_i=\sum_i f_i=0.
\end{equation}

\paragraph{First order.}
On each adjacent block $j=i+1$, differentiating
$[\mathcal X_s(t),\sigma_s(t)]=0$ at zero gives
\[
 \sigma'_{s,ij}=-(z+\operatorname{ad}_{X_s})^{-1}
               (p_j D_k\rho_s-p_i\rho_s D_k).
\]
Suppose \eqref{eq:A-survivors} admits a correction with blocks
$K'_{ij}=B\in\mathcal U$, $W'_{ij}=wI$. Differentiating the
projected commutator equations yields
\[
 L_{s,ij}(B+swI)+(\Delta c+s\Delta f)\Pi\sigma'_{s,ij}=0 .
\]
Consequently $B=\Delta c\,R_{0,ij}$ and
$B+wI=(\Delta c+\Delta f)R_{1,ij}$. Their left sides agree
modulo scalars. The third condition forces $\Delta c=\Delta f=0$.
The adjacent levels form a connected path, so the trace constraints
in \eqref{eq:A-survivors} force both vectors to vanish. This
verifies the hypothesis of Lemma~\ref{lem:A-lift}.

\subsection{Simultaneous witnesses for the induction}

\paragraph{One-site commutants.}
At $r$ use $H=A_r$ as in the two-site proof and states proportional
to $I+\epsilon X_s$. At an old vertex $u\ne r$ choose any old
neighbor $v$ and put
\[
 H=A_u+B_v+\lambda C_u B_v .
\]
Use traceless Hermitian one-site factors, $A_u$ simple, with all
off-diagonal entries of $C_u$ nonzero in that eigenbasis. Choose
$B_v$ such that $\tau_{d_v}(B_v(B_v+V_v))\ne0$, where $V_v=0$
unless $v=r$. This is possible by scaling a nonzero $B_v$.
Use states proportional to $I+\epsilon H$ and
$I+\epsilon'X_1^2$ with small positive parameters. Both are
instances of \eqref{eq:A-polynomial}, since the old system contains
at least two sites. The first marginal at $u$ has the simple
eigenbasis of $A_u$. Up to scalars the normalized partial trace
of $X_1^2$ onto $u$ is
\[
 A_u^2+2\lambda\tau_{d_v}(B_v(B_v+V_v))C_u
       +\lambda^2\tau_{d_v}(B_v^2)C_u^2 .
\]
All off-diagonal entries are nonzero for small nonzero $\lambda$.
This proves the condition at each site separately. It is tested
by injectivity of the two commutators on the traceless matrices.

\paragraph{Invertibility and independence.}
Use $\rho_s=I/D_{\rm old}$ solely to witness nonvanishing of
these auxiliary minors. Equation~\eqref{eq:A-L} becomes scalar
multiplication by $(p_j-p_i)/D_{\rm old}$, and
\[
 R_{s,ij}=\Pi(z+\operatorname{ad}_{X_s})^{-1} D_k.
\]
Take a simple path $v_0=k,\ldots,v_l=r$ in the old graph.
Place Pauli matrices $\mathsf X,\mathsf Y,\mathsf Z$ on a
two-dimensional subspace at each path site, extending them by zero
on its orthogonal complement. At $r$ choose eigenvectors of $V_r$
with different eigenvalues for the two computational basis vectors.
Put
\[
 D_k=\mathsf Z_k+\mathsf X_k,\quad
 H_*=\sum_{a=0}^{l-1}\mathsf Z_{v_a}\mathsf X_{v_{a+1}},
 \quad H=\lambda H_*.
\]
For $l=0$ the sum is empty. Both projected resolvent vectors are
traceless since $D_k$ is traceless. The operator $\mathsf Z_k$
commutes with both $X_s$, so both inner products with $\mathsf Z_k$
equal $\norm{\mathsf Z_k}^2/z\ne0$ in the Hilbert--Schmidt
inner product. It therefore suffices to separate the inner products
with $\mathsf X_k$.

Set $A_*=\operatorname{ad}_{H_*}$, $A_V=\operatorname{ad}_V$
and $q=l+1$. In a word of edge commutators acting on $\mathsf X_k$,
fewer than $l$ edges cannot reach $r$. To reach $r$ in exactly
$l$ steps the edges must be used in path order. That term is
$(2i)^l\mathsf Y_{v_0}\cdots\mathsf Y_{v_{l-1}}\mathsf X_r$,
understood as $\mathsf X_r$ when $l=0$. Hence
$A_V A_*^l\mathsf X_k\ne0$. Among words of length $q$ containing
$A_V$, a nonzero term must use it only as the last operation. Thus
\[
 ((\lambda A_*+A_V)^q-(\lambda A_*)^q)\mathsf X_k
       =\lambda^l A_V A_*^l\mathsf X_k .
\]
Commutators with Hermitian matrices are self-adjoint on complex
Hilbert--Schmidt space. Taking the difference of squared norms
of the two $q$th powers applied to $\mathsf X_k$ yields
\begin{align*}
 &\langle\mathsf X_k,
   ((\lambda A_*+A_V)^{2q}-(\lambda A_*)^{2q})\mathsf X_k\rangle\\
 &\qquad=\lambda^{2l}\norm{A_V A_*^l\mathsf X_k}^2
                 +O(|\lambda|^{2l+1}).
\end{align*}
For small nonzero real $\lambda$ this difference is nonzero.
It is the difference of the $z^{-(2q+1)}$ coefficients in the
Laurent series at infinity of the two scalar resolvents tested
against $\mathsf X_k$ with input $D_k$. The $\mathsf Z_k$ part
contributes zero at this order, and $\Pi$ preserves the tested
coordinates. The rational functions differ, so we may choose real
adjacent spacings of sufficiently large magnitude to separate them
and avoid the poles. These spacings are free, since a common shift
enforces $\Tr E=0$. This proves the required independence modulo
scalars.

\paragraph{Completion of the proof of Theorem~\ref{thm:A}.}
All the conditions just proved can be expressed by nonzero minors
in the old $H$, the two independent parameter vectors in
\eqref{eq:A-polynomial}, and $E,p,D_k$ on their trace affine
spaces, clearing the indicated inverses. The old rank condition
is available by induction. The new simple spectra are possible
with old simple spectra and sufficiently large new gaps. By the
product argument the conditions can be met simultaneously in the
nonempty open region of positive states and positive probabilities.
Auxiliary witnesses with spectral degeneracies or maximally mixed
states cause no difficulty in this argument. Now choose $t$ small
and nonzero in \eqref{eq:A-new}. Lemma~\ref{lem:A-lift} supplies
the desired rank witness with simple spectra and positive states.
Applying \eqref{eq:A-polynomial} to the enlarged system gives the
claimed order of generic quantifiers and closes the induction.
\hfill$\square$

\begin{remark}[Disconnected graphs]
If a component $C$ is untouched by the field, its Hamiltonian
$H_C$ commutes with both generators. For generic $H$ their spectra
are simple and $H_C$ is nonscalar, since unrestricted one-site
terms are allowed. Both stationary states are then polynomials
in their respective generators. Thus $(H_C,0)$ is an extra
kernel direction, and replacing $H$ by $H+aH_C$ even preserves
the two full states with the same known field. This proves necessity
of connectedness for generic uniqueness with a single perturbed
site.
\end{remark}

\section{When two-site data admit distinct physical completions}
\label{sec:completion}

A null vector of a truncated commutator system could fail to have
any stationary state realizing the observed marginals. We address
this issue in two ways. The first uses the differential of the full
observation map. The second gives a local description of the whole
feasible set, including positivity of the completing states.

\subsection{An exact ambiguity from free populations}

Let $d$ denote the total Hilbert space dimension. Use a product basis
of $L$ orthonormal for normalized trace, taking the Pauli words for
qubits. The data in this section consist of all $m=\dim L$ expectation
values per state, including every pair regardless of the interaction
graph. For a simple-spectrum $X$ write
\begin{equation}\label{eq:diag-rank}
 D_XP=(\langle j|P|j\rangle)_{j=1}^d,\qquad
 r(X)=\rank(D_X|_L),\qquad
 C(X)_{P,l}=\Tr(PX^l),\quad 1\le l<d ,
\end{equation}
using an ordered eigenbasis of $X$ and the specified basis $P$ of $L$.
Each $D_XP$ has zero sum. Pairing it with the powers $1,\ldots,d-1$
of the eigenvalues is an isomorphism from the zero-sum space to
$\R^{d-1}$ by Vandermonde interpolation. Thus $\rank C(X)=r(X)$.
Recall that the trace-one stationary Hermitian matrices have the form
\[
 R(X,a)=I/d+\sum_{l=1}^{d-1}a_l\big(X^l-\tau_d(X^l)I\big),
\]
and their measured vectors are $C(X)a$. These coordinates allow
arbitrary real populations summing to one. We will impose positivity
at the level of the physical states.

\begin{lemma}[Projection of a measurement fiber]\label{lem:bc-fiber}
Let $H$ vary over $L_G$ of dimension $h_G$, with a fixed finite
list of known offsets $V_s\in L_G$, $1\le s\le q$. Write $X_s=H+V_s$
and allow independent stationary populations. For generic $H$ and
conditionally generic positive definite stationary states, the fiber
of the observed tables contains smooth curves through the true
parameters whose Hamiltonian velocities span a space of dimension
at least
\begin{equation}\label{eq:bc-dimension}
 h_G+\sum_{s=1}^q r(X_s)-qm .
\end{equation}
If the bound is at least two, arbitrarily close nonproportional
Hamiltonians give exactly the same observations. The conclusion
also holds generically within the open set of positive populations
strictly decreasing with energy in every setting.
\end{lemma}

\begin{proof}
Put $z=(a_1,\ldots,a_q)$ and
$\mathcal F(H,z)=(C(H+V_s)a_s)_{s=1}^q$. This is a polynomial
map with $qm$ output coordinates. Restrict to the locus of maximal
rank of its full differential, with all $X_s$ simple. Both conditions
hold on a nonempty Zariski open set. Indeed simple spectrum is
witnessed by a sum of nonresonant on-site fields and translation
preserves the parameter space. Expanding a nonzero maximal minor in
$z$ gives the asserted order of generic quantifiers. At each such
$H$, both positivity and strict population order define nonempty
open domains of $z$, so the generic locus meets them densely.

Maximal rank makes the differential rank constant in a neighborhood.
The constant rank theorem gives a local level manifold with tangent
space $\ker d\mathcal F$. Projection of this tangent space to the
$H$ coordinate has kernel $\{0\}\times\ker d_z\mathcal F$.
Its image therefore has dimension
\[
 h_G+\rank d_z\mathcal F-\rank d\mathcal F
 \ \ge\ h_G+\sum_s r(X_s)-qm ,
\]
since the population derivative is block diagonal. Every tangent
vector integrates to a smooth curve in this level manifold. A velocity
with nonzero component transverse to $\R H$ gives nonproportional
Hamiltonians for all sufficiently small nonzero curve parameters.
The stationary matrices along the curve remain positive definite
by continuity. Simple spectrum and any strict population order
persist after shrinking the parameter interval.
\end{proof}

\begin{corollary}[One table in the full model]\label{cor:single-lower}
For $N\ge2$ and arbitrary site dimensions $d_i\ge2$, a generic
single positive definite stationary state of a generic $H\in L$
fails to identify the direction of $H$ from all marginals on at
most two sites, even locally.
\end{corollary}
\begin{proof}
For a sum of on-site fields with distinct total energies, products
of traceless diagonal basis matrices on one or two sites give
\[
 \sum_i(d_i-1)+\sum_{i<j}(d_i-1)(d_j-1)
\]
independent zero-sum functions of the energy label. Thus $r(H)$
is generically at least this number by a nonzero minor of $C(H)$.
Apply Lemma~\ref{lem:bc-fiber} with $h_G=m$, $q=1$ and $V_1=0$.
\end{proof}

\begin{theorem}[B. Two tables in the full model]\label{thm:B}
Let $N\ge7$ qubits have a generic $H\in L$, and fix any known
$V\in L$ before choosing $H$. For conditionally generic positive
definite stationary states of $H$ and $H+V$, respectively,
arbitrarily close nonproportional Hamiltonians with the same $V$
and perturbed positive definite stationary states give identical
one- and two-site marginals in both settings. The assertion includes
the case of strict population order.
\end{theorem}

\begin{proof}
For $N=7$ the finite certificate in
Section~\ref{sec:bc-certificate} gives $r(X)\ge127$ generically
in the full model. This follows from a minor witnessed on a path,
which is also a minor on $L$. The same bound holds simultaneously
at $H$ and $H+V$ by translation. Since $m=210$,
\eqref{eq:bc-dimension} gives at least $2\cdot127-210=44$
independent Hamiltonian velocities. For $N\ge8$ the diagonal
rank lemma proved below gives $r(X)=m-3N$ generically, hence at
least $m-6N$ velocities. Both bounds exceed one.
\end{proof}

In particular, for a fixed nonzero traceless on-site offset with
a nonzero signed calibration, Theorems~\ref{thm:A} and~\ref{thm:B}
give minimum highest marginal order three in this full qubit model
with two tables. A known field supplies at least as much information
as its calibration. The alternatives in Theorem~\ref{thm:B} have
physical positive definite completions, so nonlinear inference from
the same two tables cannot remove the ambiguity.

\subsection{A necessary and sufficient affine system}

We now allow the graph to be known. The candidate Hamiltonians
are constrained to $L_G$ while the diagonal map still acts on the
full measurement space $L$. This distinction allows a lower bound
even when every nonedge marginal has been supplied.

\begin{lemma}[Diagonal saturation]\label{lem:diag-saturation}
Suppose $G$ is a qubit graph on $N\ge8$ vertices containing a
spanning simple path. For generic $X\in L_G$ the spectrum is simple,
the map $Q\mapsto i[Q,X]$ is injective on $U$, and
\begin{equation}\label{eq:diag-saturation}
 r(X)=m-3N,\qquad
 \ker(D_X|_L)=\{i[Q,X]:Q\in U\},\qquad
 m=3N+9\binom N2 .
\end{equation}
\end{lemma}

The proof follows in Sections~\ref{sec:bc-certificate}
and~\ref{sec:bc-gluing}. First we give the consequence for
stationary completion. For a table $y$ write $\langle P\rangle_y$
for evaluation by linearity on $L$.

\begin{theorem}[C. Physical completion near the true model]\label{thm:C}
Under the hypotheses on $G$ in Lemma~\ref{lem:diag-saturation},
fix any finite list of known offsets $V_s\in L_G$, including
possibly repeated or zero offsets. For generic $H\in L_G$ take
\emph{any} positive definite stationary state of each $H+V_s$ and
let $y_s$ be its table. For $K\in L_G$ consider the affine system
\begin{equation}\label{eq:torque-affine}
 \langle i[Q,K+V_s]\rangle_{y_s}=0
 \qquad(Q\in U,\ 1\le s\le q).
\end{equation}
In a neighborhood of $(H,(y_s)_s)$, the pairs $(K,(y'_s)_s)$
admitting positive definite stationary completions are precisely
those satisfying \eqref{eq:torque-affine} with $y_s$ replaced by
$y'_s$. If the original populations strictly decrease with energy,
this order may be retained. The same statements hold if one
supplies only the one-site and graph-edge expectations.

For fixed tables let $B_y$ be the coefficient matrix in $K$.
The Hamiltonian is globally unique exactly when
$\rank B_y=h_G=3N+9|E(G)|$. Every feasible Hamiltonian belongs
to $\R H$ exactly when $\ker B_y\subseteq\R H$.
The local feasible set has dimension at least $h_G-3Nq$.
\end{theorem}

\begin{proof}
Take the finite intersection of the translated generic sets of
Lemma~\ref{lem:diag-saturation} and exclude $H=0$. Equation
\eqref{eq:torque-affine} is necessary for every feasible model,
including models far from $H$, by cyclicity of trace. For nearby
$K$, set $X=K+V_s$. The image of $C(X)$ is the orthogonal
complement in the full coordinate space of the coefficient vectors
of $\ker(D_X|_L)$, by \eqref{eq:diag-rank} and interpolation.
Thus \eqref{eq:diag-saturation} identifies this image exactly with
the tables satisfying the displayed equations in setting $s$.

To verify positivity, write the original state as $R(H+V_s,a_s)$.
Fix row and column sets $I_s,J_s$ witnessing an invertible minor
of $C(H+V_s)$ of size $m-3N$. This minor stays invertible for
nearby $K$. Keep all coefficients outside $J_s$ unchanged, and
add the following vector to the entries of $a_s$ in $J_s$,
\[
  C(X)_{I_s,J_s}^{-1}\big(y'_s-C(X)a_s\big)_{I_s}.
\]
The residual is in $\operatorname{im} C(X)$. The chosen columns
form a basis there and restriction to the chosen rows is injective
on that image. Consequently this adjustment reproduces the entire
new table. It tends to zero as $(K,y'_s)\to(H,y_s)$, preserving
positive definiteness and any strict population order. A common
neighborhood works for all finitely many states. If only graph
edges and single sites are measured, keep every missing nonedge
entry at its original value. The commutators in
\eqref{eq:torque-affine} are supported on the graph, so this
extension of the table still satisfies all equations.

For fixed data, the affine solution space is $H+\ker B_y$.
Each of its directions is feasible for sufficiently small steps by
the preceding construction, while every global alternative must
satisfy the same affine constraints. This proves both uniqueness
criteria. Each setting gives at most $3N$ independent rows.
\end{proof}

For a known open chain $h_G=12N-9$, so two or three tables leave
local dimensions at least $6N-9$ and $3N-9$, respectively. Even
all nonedge marginals and independently specified known chain
offsets leave nonproportional alternatives in both cases. For the
full graph the necessary number of tables for absolute uniqueness
is at least $\lceil(3N-1)/2\rceil$. Here the population vectors may
vary independently among preparations. Repeating measurements on
one stationary state does not supply independent new tables.
The conclusion does not extend to an imposed Gibbs law, which
links the populations to the energy levels.

\subsection{Finite certificates for the diagonal rank}
\label{sec:bc-certificate}

We prove Lemma~\ref{lem:diag-saturation}. The inclusion
$i[U,X]\subseteq\ker(D_X|_L)$ holds for any simple-spectrum $X$.
For generic $X\in L_G$ the left side has dimension $3N$. Indeed,
choose on every edge of a spanning path a real diagonal Pauli
coupling matrix $J_{ij}$ with nonzero entries of distinct absolute
values on the diagonal. If $Q\in U$ commutes with this Hamiltonian,
its infinitesimal rotations $A_i,A_j$ on the two endpoints of each
edge obey $A_iJ_{ij}=J_{ij}A_j$. Transposing and using
skew-symmetry shows $[A_i,J_{ij}J_{ij}^{\mathsf T}]=0$, so
$A_i=0$ by simple spectrum and $A_j=0$ by invertibility.
All vertices lie on the path, and the single-site action of a
traceless field on its Pauli triple is faithful. Injectivity is a
nonzero-minor condition. The simple-spectrum condition is witnessed
separately by nonresonant one-site fields. It remains to prove
$r(X)\ge m-3N$ generically. A nonzero minor of $C(X)$ on the path
suffices on any graph containing it.

For a block of $n$ qubits put $m_n=3n+9\binom n2$,
$b=\min(2^n-1,m_n-3n)$. Order the Pauli words $P_j$ of weights
one and two by weight, then lexicographically by increasing
support tuple, then by axes in $X,Y,Z$ order. Number the entire
list from one, including nonedges. Take the path Hamiltonian
\[
 A_n=\sum_{\substack{j:\, P_j\ \text{on one site}\\
               \text{or an adjacent pair}}}
       \left(((j^2+11j+3)\bmod 23)-11\right)P_j.
\]
Let $C$ denote the first $b$ columns of $C(A_n)$ and $S_1$
the first $3n$ rows of $C$. For $n=6,7$, let $G_a$, $1\le a\le3$,
be the three Pauli axes at the first endpoint, and let $C'_a$
denote the derivative of these columns in the direction $G_a$.
Set
\[
 \mathcal M=\begin{pmatrix}
 C&C'_1&C'_2&C'_3\\
 0&S_1&0&0\\
 0&0&S_1&0\\
 0&0&0&S_1
 \end{pmatrix}.
\]
The finite certificate consists of the following ranks modulo 1009.
In the last column we subtract $b+9n$ from the modular rank of
$\mathcal M$.
\begin{center}
\begin{tabular}{rrrrrr}
\hline
$n$ & $m_n$ & $\rank C$ & $\rank S_1$ & $\rank\mathcal M$ & $g_n$\\
\hline
6  &153&63 &18&189&72\\
7  &210&127&21&252&62\\
8  &276&252&24&---&---\\
9  &351&324&27&---&---\\
10 &435&405&30&---&---\\
11 &528&495&33&---&---\\
\hline
\end{tabular}
\end{center}

For reproducibility, perform all operations over $\mathbb F_{1009}$
with the Gaussian integer $i$ sent to 469, whose square is $-1$
in this field. Initialize $Y_0=I$ and $Y'_{a,0}=0$. For
$l=1,\ldots,b$ compute
\[
 Y_l=A_nY_{l-1},\qquad
 Y'_{a,l}=A_nY'_{a,l-1}+G_aY_{l-1}.
\]
The $l$th columns are the traces against $P_j$ of $Y_l$ and
$Y'_{a,l}$, respectively. Eliminate by scanning columns from
left to right, moving the first available nonzero entry to the
next pivot row, normalizing it and subtracting multiples to clear
all entries below it. Count the pivots. The accompanying script
implements this recursion and checks the ranks. All unreduced
traces are real Gaussian integers by Hermiticity. A nonzero modular
minor therefore gives a nonzero integer minor. In particular $C$
has full column rank and $S_1$ full row rank also over $\R$.
The cases $8\le n\le11$ already give the required generic lower
bound. For $n=6,7$, $b=2^n-1$ implies independence of
$I,A_n,\ldots,A_n^{2^n-1}$ by pairing with the traceless tests,
so $A_n$ has simple spectrum.

For $n=6,7$ let $Z$ be the real zero-mean functions on the
eigenvalue labels of $A_n$ under uniform counting and $S\subset Z$
the span of all one-site diagonal vectors. We have $\dim S=3n$.
On $F\in L$ internal to the block and satisfying $D_{A_n}F=0$,
consider the map
\begin{equation}\label{eq:bc-derivative}
 F\longmapsto
 \left(\left.\frac{d}{dv}\right|_{v=0}
          D_{A_n+vG_a}F \bmod S\right)_{a=1}^3 .
\end{equation}
Its rank is at least $g_n$. To see this, label the simple
eigenvalues continuously near $v=0$. The powers of the unperturbed
eigenvalues give an isomorphism on $Z$ as in \eqref{eq:diag-rank}.
Differentiating the energy moments of $F$ in the kernel, terms
involving derivatives of eigenvalues vanish because every
unperturbed diagonal entry of $F$ is zero. Hence in these moment
coordinates the three derivatives are represented by the same
row combination of the $C'_a$ as represents $F$ in the Pauli
basis. Projection of the row space of $\mathcal M$ onto its first
block has image dimension $b$. The kernel of this projection
contains the last three row groups of total dimension $9n$.
Quotienting the kernel by these groups gives exactly the image of
\eqref{eq:bc-derivative} in moment coordinates. Its dimension
is therefore $\rank_{\R}\mathcal M-b-9n\ge g_n$. Reversal of the
path gives the same certificate at the opposite endpoint.

\subsection{Joining the blocks without losing rank}
\label{sec:bc-gluing}

For $N\ge12$ partition the path into consecutive blocks of sizes
$6,7,8,9$, with at least two blocks. Indeed $12$ through $15$ are
$6$ plus one of these sizes, $16=7+9$ and $17=8+9$, after which
one can repeatedly add six. For each block of size six or seven
choose a neighboring block and orient the certificate endpoint
towards that neighbor. For size eight or nine choose a generic
simple-spectrum block with diagonal rank $m_n-3n$ and $3n$
independent one-site diagonal vectors, possible by the preceding
minors. Multiply each block Hamiltonian by a nonzero real constant
so the sum $X(0)=\sum_B X_B$ has simple spectrum. This avoids a
finite union of proper hyperplanes in the scaling parameters.
Rescaling a block changes its directional derivatives in
\eqref{eq:bc-derivative} by a common nonzero factor.

Use the product eigenbasis at zero coupling. Write $Z_B,S_B$
for the zero-mean and one-site function spaces on block $B$ and
$W_B=Z_B\ominus S_B$. Extend functions on a subset of blocks by
constants on the others. Under uniform counting of all labels,
$\operatorname{im}D_{X(0)}$ on $L$ is the orthogonal direct sum
of the internal diagonal images and $S_B\otimes S_C$ over all
unordered pairs $B,C$. Indeed products on distinct blocks
factor, and comparing different block supports leaves a zero-mean
factor paired with a constant. All cross-block two-body dimensions
are accounted for since each $S_B$ has dimension $3|B|$.
Relative to $m-3N$ the deficit therefore equals the sum of
\[
 m_6-18-63=72,\qquad m_7-21-127=62
\]
over the six- and seven-site blocks, respectively, with zero
contribution from larger blocks.

For every neighboring block pair $B,C$ add the coupling
$t\sum_{a=1}^3G_a^B\otimes G_a^C$, where the three Pauli axes are
on the two facing endpoints of this particular pair. Denote the
new Hamiltonian by $X(t)$ and its diagonal map on $L$ by $D(t)$.
The spectrum stays simple near zero, so the map is differentiable.
For $F$ internal to $B$ with $D_{X_B}F=0$, we have $F\in\ker D(0)$.
The contribution of the $B,C$ edge to $D'(0)F$ is
\begin{equation}\label{eq:bc-edge}
 \sum_{a=1}^3
 \left(\left.\frac{d}{dv}\right|_{v=0} D_{X_B+vG_a^B}F\right)
                 \otimes D_{X_C}G_a^C .
\end{equation}
In fact, for a perturbation $Y$ the derivative of the $j$th
diagonal entry is
\[
 2\operatorname{Re}\sum_{k\ne j}
 \frac{\langle j|F|k\rangle\langle k|Y|j\rangle}{E_j-E_k},
\]
by differentiating the eigenvector equation and projecting onto
the other eigenstates. Only the block-$B$ label can change in the
first matrix element. The gap then involves only $B$ and the
second matrix element on $C$ is diagonal, giving
\eqref{eq:bc-edge}. Edges not touching $B$ contribute zero.

For each small block $B$ with designated neighbor $C$, project
onto $W_B\otimes S_C$. This is orthogonal to
$\operatorname{im}D(0)$ and to the corresponding spaces for all
other directed edges, including the reversed edge because
$W_B\perp S_B$. On the kernel vectors internal to $B$, the
projected derivative has rank at least $g_{|B|}$ by
\eqref{eq:bc-derivative}, since the three diagonal vectors on the
neighbor endpoint are independent. The same projection kills
derivatives of kernel vectors internal to other blocks. Such a
derivative either has different block support or has its factor
at $B$ in $S_B$. Hence the rank gains add and fill the entire
deficit.

Finally, if $D(0)$ has rank $r$ and the induced derivative from
$\ker D(0)$ to the quotient by $\operatorname{im}D(0)$ has rank
at least $g$, choose $r$ preimages of independent old columns and
$g$ kernel vectors with independent derivative classes. Apply
$D(t)$ to these vectors, dividing the last $g$ outputs by $t$.
Their limits are independent, giving rank at least $r+g$ for all
sufficiently small nonzero $t$. The resulting path example
witnesses the required polynomial minor of \eqref{eq:diag-rank}.
This proves Lemma~\ref{lem:diag-saturation}. \hfill$\square$

The path assumption includes cycles and the complete graph.
The proof makes no claim about every branching tree. Equation
\eqref{eq:diag-saturation} also states that all first-order
isospectral directions in $L$ at the indicated generic points
come from local infinitesimal rotations. It leaves open the
existence of distant isospectral models.

\subsection{Sharp local thresholds for small systems}
\label{sec:bc-small}

The thresholds seven and eight in the preceding lower bounds also
have positive counterparts. The distinction between local and
global uniqueness is essential here. Local uniqueness means that
the Hamiltonian is restricted to a neighborhood of the true $H$.
All stationary completions of the supplied tables at such a
Hamiltonian must be considered.

\begin{proposition}[Two local thresholds]\label{prop:small-jacobian}
Assume qubits, generic $H$ in the specified parameter space and
conditionally generic positive definite stationary states with
independently variable populations. Supply all one- and two-site
expectations in each table.
\begin{enumerate}
\item In the full model, fix a known nonzero traceless one-site
field $V$. Two tables at $H,H+V$ identify the traceless $H$
locally for $2\le N\le6$. For $N\ge7$ they fail to identify
even its direction locally.
\item On a known open chain, a single table at $H$ identifies
its direction locally for $3\le N\le7$. For $N\ge8$ it fails
to do so. The two-site chain also fails by
Corollary~\ref{cor:single-lower}.
\end{enumerate}
In both positive ranges one-site expectations alone fail to
identify the direction locally. All assertions persist generically
within strict population order.
\end{proposition}

\begin{proof}
The negative results with pair tables follow from
Theorems~\ref{thm:B} and~\ref{thm:C}. For single-site data alone,
the same proof as Lemma~\ref{lem:bc-fiber} with only these rows
retained gives at least $h_G-3Nq$ Hamiltonian velocities.
This exceeds one in both positive ranges of the proposition.

For the positive results we certify ranks of $d\mathcal F$ from
Lemma~\ref{lem:bc-fiber}. Use the numbering of
Section~\ref{sec:bc-certificate}. In the full model take $V=Z_1$
and use all terms in $H$ with coefficients
$((j^2+11j+3)\bmod 23)-11$. In the chain take $H=A_N$ with the
same numbering. Use population coefficients
$a_{s,l}=l^2+(2+s)l+3$ for $1\le l<2^N$, with $s=0,1$ in the
full model and $s=0$ on the chain. These are polynomial rank
witnesses, so positivity at the witness is unnecessary.

In each setting put $X=H+sV$, with $X=H$ on the chain. The
population columns form $C(X)$ in that setting alone. For each
allowed Hamiltonian basis vector $P_j$ compute
\[
 Y_0=I,\quad Y'_0=0,\quad
 Y_l=XY_{l-1},\quad Y'_l=XY'_{l-1}+P_jY_{l-1}.
\]
The $P$ row of the derivative column is
$\sum_l a_{s,l}\Tr(PY'_l)$ for every measured word $P$.
Stack the setting blocks with the same Hamiltonian columns.
Using the modular arithmetic and elimination above gives the
following ranks, displayed as rank over number of columns.
\begin{center}
\begin{tabular}{lrrrrrr}
\hline
$N$ & 2 & 3 & 4 & 5 & 6 & 7\\
\hline
Two tables, full model & $21/21$ & $50/50$ & $96/96$ &
 $167/167$ & $279/279$ & ---\\
One table, chain & --- & $33/34$ & $53/54$ & $81/82$ &
 $125/126$ & $201/202$\\
\hline
\end{tabular}
\end{center}
Each modular rank is a lower bound on the generic real rank. For
the chain there is always a scaling symmetry
$(H,a_l)\mapsto(cH,c^{-l}a_l)$ for $c>0$, giving the matching
upper bound at $H\ne0$. Thus on the generic locus the full-model
differential is injective and the chain kernel is precisely the
scaling direction. On the chain fix one nonzero coefficient of $H$
to its true value as a local slice. In either case the inverse
function theorem applied to a square nonsingular row minor gives
local injectivity in the remaining coordinates. The claims hold
on the required open population domains by polynomial genericity.

It remains to exclude a nearby Hamiltonian matching the same
data through a remote change of population coordinates. The
population columns have full column rank in each setting, since
even the one-dimensional chain kernel has a nonzero Hamiltonian
component. An invertible row minor of each $C(X)$ therefore gives
the only possible population coefficients as continuous functions
of the nearby candidate and the fixed table. All nearby candidates
have simple spectra, so this interpolation exhausts all stationary
states. On the chain rescale the candidate to the chosen slice
first. Hence local injectivity gives the claimed local uniqueness
even with unrestricted choices of the completing states.

Finally any fixed nonzero traceless one-site qubit field is obtained
from $Z_1$ by a permutation, a local unitary and a positive rescaling.
Conjugating both Hamiltonians and all states, and applying the same
scale to $H$ and $V$, transports the statement because the space of
measured words is invariant under these changes.
\end{proof}

\section{Four stationary preparations on an open chain}\label{sec:four-chain}

Here the interaction graph is a known path. We allow arbitrary
real one-site fields and arbitrary real $3\times3$ bond matrices.
Each preparation supplies one table of exact marginals. Repeating
a measurement on copies of a given state improves precision but
contributes no new table.

\begin{theorem}[D. Four preparations are optimal on the path]\label{thm:D}
Let $N\ge8$ and fix a known nonzero traceless field $V$ at the first
qubit of an open chain. Use both $H$ and $H+V$, with four preparations
split $2+2$, $3+1$ or $1+3$ between them. For generic $H\in L_G$
and conditionally generic positive definite stationary states with
independently variable populations, the one-site and adjacent-pair
marginals determine the traceless $H$ uniquely.

For any three fixed, known offsets in $L_G$ and generic $H$,
even all pair marginals of any three positive definite stationary
states leave the direction of $H$ undetermined. Both statements continue to hold on the
open set of strictly decreasing positive populations in energy order.
\end{theorem}

\begin{proof}
The lower bound follows from Theorem~\ref{thm:C}. There are $12N-9$
unknowns, and the local set of physical solutions has dimension
at least $12N-9-9N=3N-9>1$. For sufficiency we show that four tables
generically permit elimination along the chain.

\paragraph{The equations.}
Write $b_i$ for the local field, $J_i$ for the bond multiplying
$\boldsymbol{\sigma}_i^{\mathsf T}J_i\boldsymbol{\sigma}_{i+1}$
in the Hamiltonian, and $V=v\cdot\boldsymbol{\sigma}_1$.
For a table at setting $s\in\{0,1\}$ let
\[
 x_i=\langle\boldsymbol{\sigma}_i\rangle,\qquad
 (Y_i)_{ab}=\langle\sigma_i^a\sigma_{i+1}^b\rangle .
\]
By the Pauli commutator identity, the three equations obtained from
the one-site tests at $i$, multiplied by $-1/2$ in the convention
$\langle i[Q,H+sV]\rangle=0$, are
\begin{equation}\label{eq:D-local}
 (b_i+s\mathbf 1_{\{i=1\}}v)\times x_i+
 \sum_{a=1}^3(J_{i-1})_{a,:}^{\mathsf T}\times(Y_{i-1})_{a,:}^{\mathsf T}
 +\sum_{a=1}^3(J_i)_{:,a}\times(Y_i)_{:,a}=0 ,
\end{equation}
with absent edges omitted. Put $C_u k=k\times u$. For $i<N$
stack the four block rows
\[
 \left[\, C_{x_i}\ \ C_{(Y_i)_{:,1}}\
          C_{(Y_i)_{:,2}}\ \ C_{(Y_i)_{:,3}}\,\right]
\]
to form a $12\times12$ matrix $D_i$. Once $J_{i-1}$ is known,
invertibility of $D_i$ determines $b_i$ and the three columns of
$J_i$. This starts at $i=1$. At $N$ two nonparallel $x_N$ suffice,
since the kernel of $C_u$ for $u\ne0$ is $\R u$.
Consequently these rank conditions imply uniqueness among
\emph{all} candidates on the path.

\paragraph{Which tables can be used in rank witnesses?}
For a generator $X$ let $T_X$ map the full table $y$ of one-site
and all pair expectations to the left sides of \eqref{eq:D-local}.
On the open set where both $T_H$ and $T_{H+V}$ have full row rank,
all formal tables satisfying those equations are parameterized by
\begin{equation}\label{eq:D-project}
 y=\left(I-T_X^{\mathsf T}(T_X T_X^{\mathsf T})^{-1}T_X\right)z .
\end{equation}
Take separate free vectors $z$ for the four tables. The conditions
$\det D_i\ne0$ and the nonvanishing of the squared norm of the
cross product of the first two terminal vectors become polynomial
nonvanishings after clearing denominators. It suffices to witness
each separately on this open set. Their product is then a nonzero
polynomial, even if different witnesses use different Hamiltonians.

For generic $H$ that product remains nonzero as a polynomial in
the four auxiliary vectors, by taking a nonzero coefficient.
Intersect this generic set with the two saturation conditions
\eqref{eq:diag-saturation} for $H$ and $H+V$ and with simplicity of
both spectra. For such $H$ the tables of trace-one Hermitian
commuting matrices fill $\ker T_X$ at each setting. This follows
from Lemma~\ref{lem:diag-saturation} by duality.
Indeed the population-to-table map on zero-sum population changes
is the transpose of the energy-diagonal map, and the maximally
mixed state has zero table. Positive definite populations map to
a relatively open set there, since the linear map onto $\ker T_X$
is open. The same holds upon imposing strict decrease in energy
order. Thus the product is nonzero for conditionally generic
physical populations in either domain. This argument allows the
following witnesses to be formal tables without positing a positive
completion at the witness itself.

\paragraph{Local witnesses.}
For a bond $J=\operatorname{diag}(1,2,3)$ the contributions of
$Y$ to its two ends can be prescribed independently.
Indeed the kernel of the transpose of this six-component map
consists of pairs of skew matrices $A,B$ with $AJ=JB$, by taking
the scalar products of the cross products with test vectors.
Transposing shows $[A,JJ^{\mathsf T}]=0$, hence $A=0$ by the
distinct diagonal entries of $JJ^{\mathsf T}$ and $B=0$ by
invertibility. Choosing all bonds this way makes $T_X$ surjective
for every choice of fields.

Index the four tables by $a=0,1,2,3$. Within each table index
$x_i$ and the three successive columns of $Y_i$ by $b=0,1,2,3$.
For components $c=0,1,2$ of those vectors in axis order put
\[
 j=12a+3b+c+1,\qquad (u_{ab})_{c+1}
       =((j^2+11j+1)\bmod 23)-11 .
\]
In this order the stacked matrix $D$ has determinant
$-679484730510$. Replacing $(Y_i)_{12}$ by $2(Y_i)_{21}$ in all
four tables changes the determinant to $459730070666$.
Here the matrix indices start at one. These integers, and the
fractions below, can be checked by fraction-free elimination on
the stated matrices. For clarity, the blocks used in that calculation
are
\[
 C_u=\begin{pmatrix}0&u_3&-u_2\\-u_3&0&u_1\\u_2&-u_1&0\end{pmatrix}.
\]

For $2\le i\le N-2$ choose diagonal bonds as above and the
unmodified vectors at $i$. Take all other one-site vectors zero.
In each table use the bond to the left of $i$ to cancel the
residual at $i$ while contributing zero at $i-1$. Use the bond
to the right of $i+1$ to cancel the residual at $i+1$ while
contributing zero at $i+2$. All remaining pair entries can be zero.

For $i=N-1$ take $b_N=e_3$ and the modified vectors. The third
component of the last bond's contribution at $N$ is
$(Y_{N-1})_{12}-2(Y_{N-1})_{21}=0$. Choose $x_N$ to cancel the
other two components by $e_3\times x_N$, and use the preceding
bond to correct the equation at $N-1$ as before. For a separate
witness of terminal nonparallelism, prescribe two nonparallel
terminal vectors and use the last bond to cancel the terminal
residuals with zero contribution at $N-1$.

\paragraph{The controlled end.}
By a rotation of axes at site 1 and a common positive rescaling of
both generators we can take $v=e_3$. Indeed these transformations
give invertible changes of variables and equations, preserving the
local ranks. Use the unmodified table at 1. Solve for the vector
of $b_1$ and the three columns of $J_1$ by applying $D^{-1}$ to the
stack of $-s_a e_3\times u_{a0}$. For setting patterns $0011$,
$0001$ and $0111$, the values of $\det J_1$ are, respectively,
\[
 \frac{13599380189893}{24209470755},\qquad
 \frac{24458585800633}{24209470755},\qquad\frac{26565974032}{298882355}.
\]
For example, replace in turn each of the last nine columns of
$D$ by the stacked right side. Arrange the nine determinants
in column order into a $3\times3$ matrix and divide its determinant
by $(\det D)^3$.

Take every subsequent bond to be $\operatorname{diag}(1,2,3)$.
In all four tables the assignments at site 1 satisfy its equations
by construction. Site 2 can be corrected by the next bond without
disturbing site 3, with all other one-site vectors set to zero.
For the full-row-rank requirement, varying $Y_1$ gives arbitrary
first-site contributions because the images of $C_u$ for two
nonparallel columns $u$ of $J_1$ span $\R^3$. The sign reversal
between $u\times k$ and $C_u k$ leaves these images unchanged.
The remaining bonds can independently correct every site from 2
onward. Hence both maps in \eqref{eq:D-project} have full row rank.
This supplies the final witness and completes the proof.
\end{proof}

\section{One stationary state on a known tree}\label{sec:tree}

For one stationary state use the alternating form
$\omega_\rho(P,Q)=\Tr\rho\,i[P,Q]$ on $L$, with matrix $M=M(\rho)$.
Use all rows and only the columns in $L_G$. Tests on nonedges are
allowed and all matrix entries use at most three sites.

\begin{theorem}[One state on a known qubit tree]\label{thm:tree}
Let $G$ be any tree on $N\ge3$ qubits. For generic $H\in L_G$ and
a conditionally generic positive definite stationary state $\rho$,
\[
 \ker M(\rho)\cap L_G=\R H .
\]
Thus the marginals through order three determine the Hamiltonian
line globally among nonzero candidates on $G$, allowing arbitrary
stationary completions. For a known path on $N\ge8$ sites this
order is optimal by Theorem~\ref{thm:C}.
\end{theorem}

The proof correlates the populations of several new leaves to
eliminate spurious diagonal interactions. A transverse perturbation
then fixes the relative energy scales.

\subsection{Small ranks and local population freedom}\label{sec:single-cert}
In the Pauli list of Section~\ref{sec:bc-certificate} keep the
original indices even for a sparse graph. Use coefficients
$h_j=((j^2+11j+3)\bmod 23)-11$ for all permitted terms, put
$R=\sum_{l=1}^5 l H^l$, and normalize $I+\epsilon R$ at small
$\epsilon>0$. The columns with entries $\Tr(P_j[P_a,R])$ for
allowed $j$ and all rows $a$ give the required matrix up to a common
nonzero factor. Elimination modulo $1009$ with $i\mapsto469$ gives
the following ranks. The last row is used in Section~\ref{sec:parity}.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Graph for $H$ and candidates & $N=3$ & $N=4$ & $N=5$ & $N=6$\\
\midrule
Star with center 1 & 26 & 38 & 50 & 62\\
Path in natural order & 26 & 38 & & \\
All pairs & 34 & 64 & 104 & 152\\
\bottomrule
\end{tabular}
\end{center}
The three-vertex path entry uses the star witness with relabeled sites. Each tree entry is
$12N-10$, one less than the number of columns. The function
\texttt{tree\_check()} verifies these ranks.

At any site $k$ incident to an edge the map from traceless Hermitian
polynomials $S$ in $H$ to
$v_k(S)=(\Tr SX_k,\Tr SY_k,\Tr SZ_k)$ is generically onto $\R^3$.
Use one incident edge and take the orthonormal basis obtained by
vectorizing $(I+u\cdot\boldsymbol{\sigma})/(2\sqrt2)$ for the four
sign triples $u$ of product $+1$. Distinct triples have dot product
$-1$. The reductions are $(I+u\cdot\boldsymbol{\sigma}/2)/2$ and
their transposes. Give these vectors distinct energies of sum zero.
The spectral projections are polynomials even with identity factors
on unused sites, and their differences prove the rank assertion.

For $C_v x=x\times v$, the four by four array of blocks $C_{v_{ab}}$
with $v_{ab}=v_{ba}$ and zero diagonal has determinant one when
\begin{equation}\label{eq:star-four}
 (v_{12},v_{13},v_{14},v_{23},v_{24},v_{34})
     =(e_x,e_x,e_y,e_y,e_x,e_z).
\end{equation}
Here $e_x,e_y,e_z$ are coordinate vectors. Direct elimination
suffices, and the code also verifies invertibility modulo $1009$.

\subsection{Removing leaves and recovering their scales}
\begin{proof}[Proof of Theorem~\ref{thm:tree}]
For a nonstar tree of size at least five, remove the two ends of
a longest path. They have distinct neighbors in the remaining tree.
For a star of size at least seven remove four leaves. These
reductions and the base cases above cover every tree.

Let $H$ now denote the old Hamiltonian. Adjoin $l=2$ or $4$
leaves, with old neighbors $k_a$. Write $Z_a,X_a$ for the new
Pauli matrices using separate leaf indices. Choose
\[
 H_0=H+\sum_{a=1}^l e_a Z_a,\qquad
 H(t)=H_0+t\sum_{a=1}^l D_a X_a ,
\]
where $D_a$ is traceless Hermitian at $k_a$.
Choose the parameters so that $H_0$ has simple spectrum. At zero
coupling use the state with diagonal leaf blocks
\begin{equation}\label{eq:tree-blocks}
 \sigma_z=2^{-l}\left[
        (1+\textstyle\sum_a r_a z_a)\rho+
         \sum_{a<b}z_a z_b S_{ab}\right],\qquad z\in\{\pm1\}^l .
\end{equation}
Here $\rho$ is a positive definite trace-one polynomial in $H$
and the $S_{ab}=S_{ba}$ are traceless Hermitian polynomials in $H$.
Small $r_a,S_{ab}$ ensure positivity. We impose several open
polynomial conditions on these parameters. As in the proof of
Theorem~\ref{thm:A}, separate witnesses suffice. Extend the
direct sum $\sigma(0)$ by spectral polynomial interpolation to
a normalized positive definite stationary family $\sigma(t)$
for $H(t)$.

\paragraph{The kernel at zero coupling.}
The leaf flip patterns are separate sectors of the projected
commutator at zero coupling. For a single flip at $a$, a candidate
off-diagonal block is a complex $B$ in the span of $I$ and the
three Pauli matrices at $k_a$. Test the same flip against $I$ and
all old one-site operators. Let $\Pi$ be projection onto their
complex span. Summing over the other leaf signs gives the map
\begin{equation}\label{eq:tree-off}
 B\longmapsto \Pi(B\rho_- -\rho_+ B),\qquad
 \rho_\pm=(1\pm r_a)\rho/2.
\end{equation}
This has rank four generically, as witnessed by $\rho$ maximally
mixed and $r_a\ne0$. Thus all off-diagonal candidates vanish.

The diagonal candidate can be written uniquely as
\[
 K+\sum_b F_b(Z_b-r_b I)+\sum_b c_b Z_b,
 \qquad K\in L_{G_{\rm old}},\quad F_b\text{ traceless at }k_b .
\]
The identities on unused factors are implicit. Old rows alone
test $K$ against $\rho$ since the centered signs have zero
operator-valued mean. The induction hypothesis makes $K$ a
multiple of $H$. Subtract the corresponding multiple of $H_0$.
The tests consisting of an old Pauli at $i$ times $Z_a$ give
\begin{equation}\label{eq:tree-diag}
 \sum_{b:k_b=i} C_{v_i(R_{ab})} f_b=0,\qquad
 R_{aa}=(1-r_a^2)\rho,\quad
 R_{ab}=S_{ab}-r_a r_b\rho\quad(a\ne b),
\end{equation}
where $F_b=f_b\cdot\boldsymbol{\sigma}_{k_b}$. This follows by
summing $z_a(z_b-r_b)\sigma_z$ in \eqref{eq:tree-blocks}.

For distinct neighbors choose $r_a=0$. At each $k_b$ the two
vectors $v_{k_b}(\rho)$ and $v_{k_b}(S_{12})$ are generically
nonparallel by the surjectivity just proved, so $f_b=0$.
For a star set all $r_a=0$, use maximally mixed $\rho$, and
realize a small multiple of \eqref{eq:star-four} at the common
neighbor by the $S_{ab}$. This proves full column rank in
\eqref{eq:tree-diag} in both cases. Modulo $H_0$, only the
linear combination $\sum c_a Z_a$ remains.

\paragraph{The first-order obstruction.}
If such a combination admits a first-order correction, test the
flip at leaf $a$ as in \eqref{eq:tree-off}. The derivative of the
stationary equation in the $(+,-)$ block, summed over the other
leaf signs, gives
\[
 \dot\sigma_{a,+-}
   =-(2e_a+\operatorname{ad}_H)^{-1}(D_a\rho_- -\rho_+D_a).
\]
The denominator is independent of the other signs and is invertible
by simplicity of $H_0$. Only the term flipping $a$ contributes.
The necessary correction equation is
\[
 \Pi(B\rho_--\rho_+ B)+2c_a\Pi\dot\sigma_{a,+-}=0 .
\]
Generically the last projected vector lies outside the four-column
image in \eqref{eq:tree-off}. To witness this, take the maximally
mixed old state, $r_a\ne0$, $D_a=Z_{k_a}$ and an old edge
$k_a j$ with $H=X_{k_a}X_j+Y_{k_a}Y_j$ on that edge alone.
Then $\operatorname{ad}_H^2 Z_{k_a}=8(Z_{k_a}-Z_j)$.
Expanding the resolvent for large $|e_a|$ shows a nonzero
$Z_j$ coordinate at order $(2e_a)^{-3}$, absent from the
four-column image. The witness needs only the indicated resolvent
to exist. Simplicity can be imposed separately.

All these ranks and augmented ranks are simultaneous polynomial
conditions after clearing the resolvent denominators. The old
induction minor uses precisely the free parameter $\rho$ in
\eqref{eq:tree-blocks}. Thus the choices can be made together
inside the positive domain. Every $c_a$ must vanish.
Lemma~\ref{lem:A-lift} and the polynomial genericity argument
then finish the induction.
\end{proof}

\section{One stationary state with all two-body candidates}
\label{sec:parity}

\subsection{The exact rank of the skew form}

\begin{theorem}[Parity of the single-state kernel]\label{thm:parity}
Let $N\ge3$ qubits have a generic $H\in L$ and a conditionally
generic positive definite stationary state $\rho$. Write
$m_N=3N+9\binom N2$. Then
\begin{equation}\label{eq:parity}
 \dim\ker M(\rho)=\delta_N=
 \begin{cases}
  1&N\equiv1,2\pmod4,\\
  2&N\equiv0,3\pmod4 .
 \end{cases}
\end{equation}
In the first case, three-site marginals determine $\R H$ globally,
and order three is optimal. In the second case, adding one prescribed
weight-three Pauli test row to $M$ makes its kernel one-dimensional
generically. This row may use four-site expectations.
\end{theorem}

The parity obstruction refers to the skew form. We will see in
Section~\ref{sec:four-lift} that the marginal data can give a
strictly stronger conclusion.

\begin{proof}
The lower bound in \eqref{eq:parity} follows since $M$ is real
skew-symmetric, $H$ lies in its kernel, and $m_N$ is odd exactly
in the first two residue classes. Section~\ref{sec:single-cert}
supplies the four bases $N=3,4,5,6$. We add four spins at a time.

For $n$ old spins let $H$ be their full two-body Hamiltonian. Number
the new spins separately by $a=1,\ldots,4$. Set
\[
 H_0=H+\sum_a e_a Z_a,\quad H(t)=H_0+tV,\quad R(t)=p(H(t)),
\]
where $V$ is a sum of products of an old one-site Pauli and $X_a$
or $Y_a$. The coefficients of the real polynomial $p$ are free
through degree $2^{n+4}-1$. We may use $R(t)$ directly in $\omega$.
Indeed, for $d_*=2^{n+4}$ use
$I/d_*+\eta(R(t)-\Tr(R(t))I/d_*)$ with small $\eta>0$.
This is positive definite of trace one and scales the skew form
by $\eta$ without changing its rank.

For a Pauli word, its flip set consists of the new sites bearing
$X$ or $Y$. At zero coupling different flip sets do not pair,
since $R(0)$ is diagonal on the new spins. With empty flip set
the full list splits into
\[
 L_{\rm old},\qquad
 \mathcal F=\{\sigma_i^\alpha Z_a\}_{i,\alpha,a},\qquad
 \mathcal D=\{Z_a,\ Z_a Z_b\ (a<b)\}.
\]
There are $12n$ words in $\mathcal F$ and ten in $\mathcal D$.
We use the same letters for their spans. Retain all words except
$\delta_n$ old ones. We now specify the omission and prove three
polynomial nonvanishing conditions.

\paragraph{The empty flip set apart from $\mathcal D$.}
An alternating matrix of rank $r$ has a nonsingular principal
submatrix of size $r$, by successive two-dimensional pivots.
Fix such an index set witnessing the old generic rank
$m_n-\delta_n$. The minor on these old indices together with all
of $\mathcal F$ is generically nonzero. To see this take $H_0$
simple and use \eqref{eq:tree-blocks} with $r_a=0$ for all four
spins. Arbitrary such blocks are available from a single polynomial
$p$ by interpolation on the disjoint translated old spectra.
Old words and $\mathcal F$ do not pair since the first sign moments
vanish. Distinct old sites in $\mathcal F$ commute. At each old
site the resulting block is, up to a common factor, precisely the
array in \eqref{eq:tree-diag} with all four $F_b$ present.
The surjectivity and determinant in Section~\ref{sec:single-cert}
give a polynomial witness for each site, taking $\rho$ maximally
mixed for that particular witness. These finitely many polynomials
and the old minor are nonzero simultaneously in the parameters
$H,\rho,S_{ab}$ of \eqref{eq:tree-blocks}. Here $\rho$ and the
traceless $S_{ab}$ use independent centered power coefficients
at the same $H$. Only $\rho$ includes the trace-one constant.
We intersect these conditions before interpolating the blocks.
This proves the asserted
minor is nonzero as a polynomial in $H,e,p$. We do not require
the first sign moments to vanish in later steps.

\paragraph{The two-flip blocks.}
A given pair of new flips has four Pauli words. In the computational
basis on the pair these are the real and imaginary transition
directions on two disjoint pairs of basis strings. With $H=0$ and
$p(x)=x$, the two population differences are proportional to
$e_a+e_b$ and $e_a-e_b$. Both are nonzero for distinct positive
energies, proving nonsingularity.

\paragraph{One flip and the ten diagonal words.}
Let $\mathcal X$ denote the union of the single-flip sectors and
put
\[
 A=\omega_{R(0)}|_{\mathcal X\times\mathcal X},\qquad
 B=\omega_{R'(0)}|_{\mathcal X\times\mathcal D}.
\]
We claim that both $A$ and
\begin{equation}\label{eq:liftblock}
 \begin{pmatrix} A&B\\-B^{\mathsf T}&0_{10\times10}\end{pmatrix}
\end{equation}
are generically invertible. The following fixed six-spin calculation
works for every $n$. Use just two active old spins, numbered 1 and 2,
and number the new spins 3 to 6. In this six-spin list take the
coefficients of Section~\ref{sec:single-cert} for the old terms and
also for each allowed term of $V$ between the two active sites and
the new sites. The indices include all omitted words. Set the new
$Z$ coefficients to $1,2,4,8$, respectively, and
$p(x)=\sum_{j=1}^9 j x^j$.

There are $4\cdot 2(1+6+3)=80$ one-flip words. Using the same
modular reduction as before gives
\[
 \begin{gathered}
 \rank A=80,\qquad \rank\!\begin{pmatrix}A&B\\-B^{\mathsf T}&0\end{pmatrix}=90,\\
 (\Tr Z_a R(0))_{a=1}^4\equiv(521,239,509,64)\pmod{1009}.
 \end{gathered}
\]
For clarity, in the rank calculation omit the common $i$ from
$\omega$. Starting from $W_0=I,W'_0=0$, use
$W_j=H_0 W_{j-1}$ and $W'_j=V W_{j-1}+H_0 W'_{j-1}$.
Use the two sums with coefficients $j$ to form the traces
$\Tr(P[Q,R(0)])$ and $\Tr(P[Q,R'(0)])$.
This is the function \texttt{lift\_check()}.

For any further old spins take zero couplings to them at this
witness, so both matrices $R(0)$ and $R'(0)$ have identity factors
there. The extra single-flip words carry one spectator Pauli.
Their pairings with active words and their rows in $B$ vanish.
Different spectator labels or axes have zero trace pairing. For
each fixed spectator Pauli and new site $a$, the two words with
$X_a,Y_a$ give a skew block with off-diagonal entry proportional
to $\Tr Z_a R(0)\ne0$. Factors from spectator traces are powers
of two. This proves the claim for all sizes.

\paragraph{Lifting the rank.}
Take the intersection of the three nonvanishing conditions in the
common polynomial parameters $H,e,p,V$. On the retained list
excluding $\mathcal D$ the matrix $C(0)$ is now invertible.
The block on $\mathcal D$ itself is identically zero for all $t$,
since its elements commute. The off-diagonal block from $\mathcal D$
to the retained list is zero at $t=0$. Its derivative is $B$ in
the single-flip rows and zero elsewhere because every term of
$R'(0)$ contains just one insertion of $V$. The Schur complement
of $C(t)$ is therefore
\[
 t^2 B^{\mathsf T} A^{-1} B+O(t^3).
\]
Its leading coefficient is invertible by \eqref{eq:liftblock}.
For small nonzero $t$ the retained principal minor is nonsingular.
It has size $m_{n+4}-\delta_n$ and $\delta_{n+4}=\delta_n$.
This completes the rank induction. The layered genericity conclusion
follows as in Theorem~\ref{thm:A}. Corollary~\ref{cor:single-lower}
gives optimality when $\delta_N=1$.

\paragraph{An extra test row.}
For completeness, a generic two-body $H$ on $N\ge3$ qubits has
centralizer $\R H$ within $L$ \cite[Theorem 3.1 and subsequent
genericity argument]{RD}. Here is a short witness. Take
$H=\sum h_i X_i+\sum_{i<j}J_{ij}Z_iZ_j$ with all coefficients
nonzero, the $h_i^2$ distinct and the $J_{ij}^2$ distinct.
For a commuting $K$, the coefficients with $Z_i$ and two transverse
axes at $j,k$ force the transverse-transverse block of $K_{jk}$
to vanish. The linear map on this block is proportional to
$J_{ij}R\otimes I+J_{ik}I\otimes R$, where $R$ is a quarter turn,
with eigenvalues proportional to $i(\pm J_{ij}\pm J_{ik})$,
all nonzero. The $X_iY_j,Y_iX_j$ equations then kill the
$X_iZ_j,Z_iX_j$ terms. The $Y_iY_j,Z_iZ_j$ equations kill the
$Y_iZ_j,Z_iY_j$ terms by $h_i^2\ne h_j^2$. The $X_i Z_j$ equations
now eliminate single-site $Y_i$, and the $Y_i Z_j$ equations
force all remaining $X_i$ and $Z_iZ_j$ coefficients to be in one
common ratio to those of $H$. Single-site $Y_i$ equations eliminate
the residual local $Z_i$ terms.

For $\rho$ proportional to $I+\epsilon H$, tests on all words of
weight at most three detect the full commutator $[K,H]$, which has
weight at most three. Thus the enlarged matrix generically has rank
$m_N-1$. Intersect this rank condition with the generic rank
condition on $M$ in the common parameters. The witness
$I+\epsilon H$ need only certify the enlarged rank. When
$\delta_N=2$ at least one added row raises the rank on this
intersection at some point.
Permutations and local Pauli-axis rotations act transitively on
weight-three words up to sign and preserve the model. Hence any
one fixed such row gives the rank increase generically. The
commutator of its test word with a two-body word may involve four
sites. This proves the last assertion.
\end{proof}

\subsection{A single state in the full three- and four-qubit models}
\label{sec:four-lift}

For one state $\rho$ write $M$ for the skew matrix
$M_{ab}=\Tr\rho\,i[P_a,P_b]$ on the full space $L$.
The measured triples include the lower-order marginals.
The four-qubit case illustrates why the dimension of $\ker M$
alone need not decide identifiability.

\begin{theorem}[Three and four qubits]\label{thm:four-lift}
For $N=3$ or $4$ qubits, a generic $H\in L$ and a conditionally
generic positive definite stationary state $\rho$ have the following
property. The marginals of $\rho$ on at most three sites determine
both $\R H$ and the full state $\rho$ among all nonzero traceless
Hamiltonians in $L$ and their stationary states. The highest marginal
order three is optimal in this model. For four qubits one has
$\dim\ker M=2$ generically.
\end{theorem}

\begin{proof}
For three qubits the state is observed in full. The map
$K\mapsto[\rho,K]$ on the $36$-dimensional $L$ has rank at most
$35$ since it kills $H$. Below we certify rank $35$ at one witness.

For four qubits $\dim L=66$. The matrix $M$ kills $H$ and has
even rank, so its rank is at most $64$. On the rank-$64$ locus
take any real basis $P,Q$ of $\ker M$, identified with operators.
Let $R$ be the orthogonal projection of the state onto the span of
all Pauli words of weight at most three, including the identity.
Thus $R$ is known. Let $\mathcal W$ be the real linear span of
the $81$ words of weight four. A completion has the form $R+Z$,
$Z\in\mathcal W$. Define the observable real linear map
\begin{equation}\label{eq:four-lift}
 \begin{aligned}
 \mathcal D_{P,Q}\colon\mathcal W^2\oplus\R^2
   &\longrightarrow \{A\in\C^{16\times16}\mid A^*=-A\},\\
 (U_1,U_2,a,b)&\longmapsto
    [P,U_1]+[Q,U_2]+a[P,R]+b[Q,R].
 \end{aligned}
\end{equation}
Its rank is independent of the chosen basis, since a change of
basis mixes the two blocks and the two final columns by invertible
transformations. Every compatible nonzero $K$ lies in $\ker M$
by the two-site tests. Writing $K=aP+bQ$, stationarity gives
\[
 \mathcal D_{P,Q}(aZ,bZ,a,b)=0 .
\]
Hence $\rank\mathcal D_{P,Q}\le163$ out of $164$ columns.
Equality determines the line of $(a,b)$ and also $Z$ by division
using a nonzero coordinate. This proves uniqueness even if the
alternative completion is allowed to be any trace-one Hermitian
matrix. In particular, this argument accounts for all unobserved
four-site coordinates.

\paragraph{Exact rank witnesses.}
For $n=3,4$, order the Pauli words $P_j$ of weights one and two
by increasing weight, then lexicographically by the support tuple,
then by axes in $X,Y,Z$ order. Number them from one. Use all pairs
and put
\[
 h_j=((j^2+11j+3)\bmod 23)-11,\qquad
 H=\sum_j h_j P_j,\qquad \rho=2^{-n}(I+H/1024).
\]
These are positive definite stationary witnesses because
$\norm H_\infty\le 66\cdot11<1024$. For four qubits $R=\rho$.
In both ranks we may drop the scalar and the nonzero common
factor in $\rho$ when taking commutators. For the four-qubit
skew matrix use $M_{ab}$ rescaled to $-i\Tr(P_a[H,P_b])$.

Reduce Gaussian integers to $\mathbb F_{1009}$ by $i\mapsto469$,
whose square is $-1$ in this field. Exact elimination gives
\begin{enumerate}
\item On three qubits the $64\times36$ matrix with columns
$[H,P_j]$ in ordinary matrix coordinates has rank $35$.
\item On four qubits the pivot columns of the rescaled $M$ are
$1,\ldots,64$. Take $k$ in its kernel with $k_{65}=1$, $k_{66}=0$,
and write $Q=\sum_j k_j P_j$. With $P=H$ the following
$256\times163$ matrix has rank $163$,
\[
 \left[\ ([H,W])_{W}\quad ([Q,W])_{W}\quad [Q,H]\ \right],
\]
where $W$ runs over the $81$ weight-four Pauli words and each
commutator is flattened into one column.
\end{enumerate}
The accompanying function \texttt{four\_check()} constructs each
matrix by Kronecker products and ordinary matrix multiplication.
For the second calculation, after left-to-right Gauss--Jordan
reduction of $M$, the first $64$ entries of $k$ are the negatives
of the first $64$ entries in column $65$ of the reduced matrix.

Here is the lift to characteristic zero. The first $64$ columns
of the real rescaled $M$ are independent by the nonzero modular
minor, and the even-rank bound gives equality. The rescaled entries
are integers, since the trace expression is both real and a Gaussian
integer. Solving for $k$ on the same minor over the rationals uses
denominators prime to $1009$, so its reduction is precisely the
vector just used. Also $h_{66}=-9$, hence $H,Q$ form a basis.
The last displayed matrix consists of columns of
\eqref{eq:four-lift} up to nonzero scaling, omitting $[H,R]=0$.
Clearing the denominators preserves its nonzero modular minor,
which proves independence over $\C$ and hence over $\R$. The
three-qubit calculation lifts directly.

Finally, on the open set where this skew minor and $h_{66}$ do
not vanish, $P=H$ and the same free-coordinate rule for $Q$
give a basis rational in the model and state parameters. A nonzero
minor of the lifted map, with denominators cleared, gives a polynomial
witness. Using the parametrization \eqref{eq:A-polynomial} and
excluding spectral degeneracies proves genericity first in $H$ and
then in the stationary populations. The three-qubit witness gives
the same quantifier order directly. Corollary~\ref{cor:single-lower}
rules out recovery of the line from all two-site marginals in
both full models.
\end{proof}

\subsection{Global recovery on seven and eight qubits}
\label{sec:bc-local}

A tangent test can exclude distant solutions. A simple-spectrum
alternative contributes an entire linear space of tables through
the observed point. Every direction of that space must be tangent
to the same polynomial image at a generic observed point, even if
the alternative is exceptional.

\begin{theorem}[Seven and eight qubits]\label{thm:single-local}
For $N=7,8$ qubits in the full two-body model, a generic $H\in L$
and a conditionally generic positive definite stationary state
$\rho$ are determined by the marginals through order three, up to
a nonzero real scalar on $H$. This is global among nonzero candidates
and their stationary completions. Order three is optimal.
\end{theorem}

\begin{proof}
Put $d=2^N$, $m=\dim L$. For $P$ ranging over Pauli words of weights
one through three, define
\[
 c(K)_P=\Tr(PK),\qquad C_3(K)_{P,l}=\Tr(PK^l),\quad 1\le l<d,
 \qquad \mathcal Y(K,a)=C_3(K)a.
\]
These are the readings of \eqref{eq:A-polynomial} for arbitrary
real coefficients $a$. Write $y=\mathcal Y(H,a)$, $J=d\mathcal Y$
at $(H,a)$, and $h$ for the coefficients of $H$. Take $H,Q$
spanning the kernel of the observed skew matrix $M(y)$.
We prove below the following generic properties, with $j=m+d-2$,
\begin{align}
 \rank C_3(H)&=d-1,\quad
 \rank J=j,\quad \rank[\,J\ \ c(Q)\,]=j+1 ,
 \label{eq:tg-ranks}\\
 &\text{every nonzero real combination of $H,Q$ has simple spectrum.}
 \label{eq:tg-simple}
\end{align}

\paragraph{Why the ranks give global uniqueness.}
At generic $(H,a)$ the velocity of \emph{any} differentiable
curve through $y$ in the image of $\mathcal Y$ lies in
$\operatorname{im}J$. To see this without assuming a differentiable
choice of parameter preimages, choose $j$ output components $u$ with
independent differentials at some point. They are algebraically
independent, since their image has interior by the submersion
theorem. On any chart $h_\kappa\ne0$ the transformation
$(H,a_l)\mapsto(H/h_\kappa,h_\kappa^l a_l)$ leaves the output unchanged.
There are only $j$ remaining variables. Each other component $v$
therefore satisfies a polynomial relation $F_v(u,v)=0$, obtained
by clearing denominators in its minimal polynomial over $\R(u)$.
This relation holds identically on the original parameter space
by polynomiality. In characteristic zero the minimal polynomial
is separable, so $(\partial_v F_v)(u,v)$ is nonzero generically.
Impose these finitely many nonvanishing conditions together
with independence of the differentials of $u$ and \eqref{eq:tg-ranks}.
In the remaining coordinates the Jacobian of the relations is
diagonal with nonzero diagonal entries. Their common tangent
space has dimension $j$ and contains $\operatorname{im}J$, proving
the claim. Regularity is required only at the true output. In
particular we do not need a regular parameterization of a
competing completion.

If $K$ is any compatible nonzero candidate, then $K\in\ker M(y)$
and \eqref{eq:tg-simple} makes it simple. Thus $y=C_3(K)b$ for
some real $b$. The line $y+s c(K)=C_3(K)(b+s e_1)$ lies in the
polynomial image, whether or not every point is a positive state.
Hence $c(K)\in\operatorname{im}J$. Since $c(H)$ is already a
population column, \eqref{eq:tg-ranks} implies $K\in\R H$.
Simple spectrum and injectivity of $C_3(H)$ fix the full state,
since $C_3(\lambda H)$ has the same columns scaled by $\lambda^l$.
This step uses simplicity on the whole real pencil. For example,
a degenerate $K=Z_1$ commutes with $(I+\eta X_2)/d$ for
$0<\eta<1$, yet no polynomial in $K$ can reproduce its $X_2$ reading.
Corollary~\ref{cor:single-lower} proves optimality.

\paragraph{The tangent certificate.}
All the following computations use $\mathbb F_{65537}$ with
$i\mapsto256$. Number the one- and two-site words by increasing
weight, lexicographic support and then axes $X,Y,Z$, starting at one.
Use
\[
 h_k=((k^2+11k+3)\bmod 23)-11,\qquad
 a_l=l\ (1\le l\le5),\qquad a_l=0\ (l>5).
\]
This is a polynomial witness. Scaling all $a_l$ by a sufficiently
small positive constant preserves the ranks, kernel and pencil
and gives positive definiteness. The first $m-2$ columns of $M(y)$
are independent. Let $q,q'$ be its kernel basis with last two
coordinates $(1,0),(0,1)$ respectively, and write $Q$ for the
operator with coefficients $q$. Here $h_m$ equals $11,-8$ for
$N=7,8$, respectively. Solving on the same pivot rows and columns
defines this basis rationally in the real parameters on the
corresponding minor chart.

Differentiating $M(\mathcal Y(H,a))h=0$ gives
$M(y)v=-M(J(v,b))h$. To compute the rank of $[J\ \ c(Q)]$, apply
the linear map $z\mapsto -M(z)h$ to its columns and stack the result
above the matrix. This adds the block
$[\,M(y)\ \ 0\ \ {-M(c(Q))h}\,]$ without changing rank.
The last column of this block belongs to $\operatorname{im}M(y)$,
since its inner products with $h,q$ vanish by trace cyclicity.
Solve $M(y)w=-M(c(Q))h$. Subtraction of the $w$ combination of
the Hamiltonian columns leaves the new lower column
$c(Q)-(\partial_H\mathcal Y)w$. With $u(v)=(\partial_H\mathcal Y)v$
define
\[
 E=[\,C_3(H)\ \ u(q)\ \ u(q')\,],\qquad
 E_+=[\,E\ \ c(Q)-u(w)\,].
\]
For $u(v)$ compute $W_0=I$, $W'_0=0$,
$W_l=HW_{l-1}$ and $W'_l=HW'_{l-1}+V W_{l-1}$, with $V$ the
operator of $v$, and take $c(\sum_{l=1}^5 lW'_l)$.
Exact elimination gives
\begin{center}\small
\begin{tabular}{rrrrrrrr}
\toprule
$N$ & $m$ & $\rank M$ & $\rank C_3$ & $\rank E$ &
 $\rank E_+$ & $\rank J$ & $\rank[J\ \ c(Q)]$\\
\midrule
7 &210&208&127&128&129&336&337\\
8 &276&274&255&256&257&530&531\\
\bottomrule
\end{tabular}
\end{center}
The last two ranks are the skew rank plus the respective restricted
ranks by block elimination. The rank of $J$ is at most $j$ by
scaling. Thus all modular lower bounds attain the real upper bounds.
The denominators defining $q$ are units at the modular witness,
so clearing them preserves nonvanishing.

\paragraph{Excluding all real spectral degeneracies.}
Put
\[
 f_t(x)=\det(xI-H-tQ),\qquad
 D(t)=\operatorname{Res}_x(f_t,\partial_x f_t).
\]
Here $d$ is divisible by four, so $D$ is the discriminant, with
degree at most $d(d-1)$ by homogeneity. For real $t$ it is a
product of squares of real eigenvalue differences. If it has full
degree and is squarefree, it has no real zero, since any real
zero of a nonnegative polynomial is multiple. Its leading
coefficient is the discriminant of $Q$, covering the point at
infinity. For the same witnesses the modular checks are
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$d$ & $\deg D$ & $D(0)$ & leading coefficient &
$\operatorname{Res}_t(D,D')$\\
\midrule
128 &16256&2873&7023&42173\\
256 &65280&7043&63316&6263\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, $3$ has order $65536$ modulo $65537$.
Compute $f_t$ at the $2d$-th roots of unity by Hessenberg
similarity and expansion of leading principal characteristic
polynomials. The coefficient of $x^k$ has degree at most $d-k$
in $t$. Interpolate each such coefficient and evaluate it on all
$65536$ nonzero field elements using finite Fourier transforms.
Take the Euclidean resultant at each point and interpolate $D$.
Its degree bound is strictly below $65536$, so there is no aliasing.
The final resultant is again computed by the Euclidean algorithm.
These nonzero results lift after clearing denominators, exactly
as for the ranks. They prove \eqref{eq:tg-simple} generically,
without inferring real spectral information directly from finite
field eigenvalues. The polynomial coefficient argument of
Theorem~\ref{thm:A} gives genericity first in $H$ and then in the
stationary populations, completing the proof.
\end{proof}

\paragraph{An independent test of the whole pencil.}
There is a second way to certify \eqref{eq:tg-simple} at the same
rational witnesses. For $K=xH+zQ$ and standard coordinate vectors
$e_0,e_1$ (numbering from zero) set
\[
 F_b(x,z)=\det\!\left[e_b^{\mathsf T}K^{r+s}e_b\right]_{0\le r,s<d},
 \qquad b=0,1.
\]
Each term has degree $D=d(d-1)$. If the minimal polynomial of
$K$ has degree less than $d$, a common column relation forces
both determinants to vanish. The following entries are the
constant and leading coefficients of $F_b(1,t)$ modulo $65537$,
followed by the degree of the gcd of the two polynomials.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$d$ & $F_0(1,0)$ & $F_0(0,1)$ & $F_1(1,0)$ & $F_1(0,1)$ &
$\deg\gcd$\\
\midrule
128&5285&22707&41391&16705&0\\
256&51527&44374&44598&15682&0\\
\bottomrule
\end{tabular}
\end{center}
Indeed, interpolate the moments of orders $0,\ldots,2d-2$ on
the $2d$-th roots of unity, evaluate them on the $d^2$-th roots
and interpolate the determinants there. Each moment has degree
at most its order and $D<d^2$. Both degrees are preserved by
reduction, so the binary resultant is nonzero after lifting.
The two forms therefore have no common complex projective root,
including at infinity. Every real member is Hermitian, hence a
minimal polynomial of degree $d$ gives simple spectrum. As before,
nonvanishing persists generically on the kernel chart.

\subsection{Global recovery on eleven and twelve qubits}
\label{sec:eleven}

For eleven and twelve qubits we replace the high-degree spectral
calculation by a test of how the kernel changes with the populations.
We first prove a statement about generic pairs of Hamiltonians,
then show why it applies to the particular pair selected by the
observations.

\begin{lemma}[Spectra on a generic two-body pencil]\label{lem:cyclic-pencil}
For a generic pair $A,B\in L$ in the full qubit model, every
nonzero real combination of $A,B$ has simple spectrum.
\end{lemma}
\begin{proof}
We exhibit a pair for which every projective combination over
$\C$ is cyclic, meaning its minimal polynomial has degree $d=2^N$.
Equivalently, every eigenspace has dimension one by Jordan form.
This suffices for algebraic genericity. Indeed, failure of cyclicity
of $K=xA+zB$ means that all maximal minors of the matrix with
columns $\operatorname{vec}(K^l)$, $0\le l<d$, vanish. These are
binary forms of degree $d(d-1)/2$. At the indicated witness choose
a nonzero such form and a fixed linear combination of the others
avoiding its finitely many projective zeros. This is possible by
avoiding finitely many proper hyperplanes in the coefficients.
Their resultant is nonzero and remains so generically (take its
squared modulus if needed). For Hermitian matrices cyclicity
implies simplicity.

First take diagonal $A,B$ with free coefficients on $Z_i,Z_iZ_j$.
For $u\in\{\pm1\}^N$ write $E_u(t)$ for the corresponding diagonal
entry of $A+tB$. Generically $B$ is simple and the crossings
$t_{uv}$ of distinct entries are all distinct for distinct unordered
pairs. In fact differences of the feature vectors
$((u_i)_i,(u_i u_j)_{i<j})$ are projectively distinct. Up to exchanging
$u,v$, their single-site entries give the changed sites and their
signs, and products with a changed site give all unchanged signs.

Perturb the pencil to $A+\epsilon\sum_i X_i+tB$. Near each crossing
$(t_{uv},\lambda_{uv})$, where $\lambda_{uv}=E_u(t_{uv})$, eliminate
all but $u,v$ in $\lambda I-A-tB-\epsilon\sum_iX_i$ by a Schur
complement. The eliminated block is invertible there. If $s$ is
the Hamming distance of $u,v$, the off-diagonal entry of the
complement is
\[
 -\epsilon^s\left(
 \sum_{\gamma:u\leadsto v,\ |\gamma|=s}
 \prod_{w\in\gamma\setminus\{u,v\}}(\lambda-E_w(t))^{-1}
 + O(\epsilon)\right).
\]
Here $\gamma$ runs over shortest paths in the cube. This follows
from the Neumann series of the eliminated inverse, since each
insertion flips just one bit. For $s=1$ the term is the direct
matrix entry with empty product. All coefficients are analytic
near the crossing. The leading sum at the crossing is generically
nonzero. To witness this separately for each pair, write
$S=\{i:u_i\ne v_i\}$ and take
\[
 A=\sum_{i\notin S}u_i Z_i+
    \sum_{i<j,\ i,j\in S}u_i u_j Z_iZ_j .
\]
Only $u,v$ maximize $A$. Choose $B$ separating them. The crossing
is at $t=0$ and all internal denominators are positive. Since the
leading sums are rational in the diagonal coefficients, the
nonvanishing requirements hold simultaneously for generic $A,B$.

For small nonzero $\epsilon$ the indicated entry is nonzero in a
fixed complex neighborhood of each crossing. Thus the nullity is
at most one there. If noncyclic members persisted for arbitrarily
small such $\epsilon$, compactness of the projective parameter
would give a limiting repeated eigenvalue of the diagonal pencil.
The limit cannot be at infinity since $B$ is simple (use the chart
$1/t$). At finite $t$ the eigenvalues stay bounded, so a subsequence
would converge to one of the crossings just excluded. This proves
the required cyclic witness.
\end{proof}

\begin{lemma}[Variation of the kernel pencil]\label{lem:moving-pencil}
In the full qubit model let $y=C_3(H)a$, where
$C_3(H)_{P,l}=\Tr(PH^l)$ for Pauli words $P$ of weights one through
three and $1\le l<2^N$. Suppose generically
$\ker M(y)=\operatorname{span}\{H,Q\}$
with $H,Q$ independent. If the generic rank of
\[
 b\longmapsto M(C_3(H)b)q
\]
is $m-2$, where $q$ represents $Q$, then every nonzero real
member of the observed kernel has simple spectrum generically.
\end{lemma}
\begin{proof}
Adding a multiple of $H$ to $Q$ does not affect this map since
$M(C_3(H)b)h=0$ for all $b$, with $h$ the coefficients of $H$.
Choose two coordinate positions on which the kernel projects
isomorphically, and fix the two coordinates of $q$ so that $H,Q$
remain independent on an open chart. This defines $Q$ rationally.
At fixed $H$, differentiating the kernel equation gives
\[
 M(y)\, (\partial_a q)b=-M(C_3(H)b)q .
\]
The right side is perpendicular to $h,q$ since the matrix is skew
and kills $h$. By hypothesis it sweeps this whole complement.
The restriction of $M(y)$ to the coordinate slice with the two
chosen entries zero is an isomorphism onto that complement.
Thus $\partial_a q$ is onto the slice. The map
$(H,a,s,t)\mapsto(H,sH+tQ(H,a))$ is a submersion at $s=0,t=1$.
Its image contains an open set, so the nonzero polynomial condition
in Lemma~\ref{lem:cyclic-pencil} pulls back to a nonzero rational
condition. Fix $s,t$ with $t\ne0$ witnessing nonvanishing before
clearing denominators. The two pairs span the same pencil.
The coefficient argument of Theorem~\ref{thm:A} gives genericity
first in $H$ and then in the positive stationary populations.
\end{proof}

\begin{theorem}[Eleven and twelve qubits]\label{thm:eleven}
For $N=11,12$ in the full two-body model, the marginals through
order three of one conditionally generic positive definite stationary
state of a generic $H$ determine both the Hamiltonian line and the
full state globally. Order three is optimal for the line.
\end{theorem}

\begin{proof}
Use the notation of Section~\ref{sec:bc-local}. We verify the
two properties \eqref{eq:tg-ranks} and \eqref{eq:tg-simple}.
For the latter we apply Lemma~\ref{lem:moving-pencil}.
The tangent argument following \eqref{eq:tg-simple} then applies
without change, and Corollary~\ref{cor:single-lower} excludes
two-site recovery.

\paragraph{A sparse witness.}
Here the Pauli enumeration is chosen for fast multiplication.
For two $N$-bit masks $f,z$ use
\[
 P(f,z)|x\rangle =
 i^{|f\wedge z|}(-1)^{z\cdot x}|x\mathbin{\oplus} f\rangle .
\]
Here $|\cdot|$ counts set bits, $\wedge,\vee$ denote bitwise intersection and union,
$\oplus$ denotes addition modulo two on each bit and $z\cdot x$
is the binary dot product. Order the nonidentity words of weight
at most three by $(|f\vee z|,z,f)$, using the ordinary unsigned
integer orders on the masks. The first $m$ words are the ones of
weight at most two. Starting at $k=1$ set
\[
 h_k=\begin{cases}
 (k^2+11k+3)\bmod 101,& |f_k|\le1,\\
 0,& |f_k|>1
 \end{cases}
 \quad (k\le m),\qquad
 a_1=1,\quad a_2=2,\quad a_l=0\ \ (l>2).
\]
Only the witness is sparse. The candidates, derivatives and
commutator rows use the complete model.

Write $C=C_3(H)$ and $y=C a$. Compute over $\mathbb F_{41}$
with $i\mapsto9$. The first $m-2$ columns of $M(y)$ are independent.
Choose its null vector $q$ with final two coordinates $(0,1)$.
The last word is a two-site $YY$, so $h_m=0$. Here we use
$\kappa=m-1$ in the scaling chart. The penultimate coefficients
are $22,78$ for $N=11,12$, respectively, both nonzero modulo $41$.
Thus $h,q$ are independent. With $Q$ the operator of $q$, put
\[
 B=\big[\, M(C_{\cdot l})q\,\big]_{1\le l\le m+16},
 \qquad u(v)=c\big(V+2(HV+VH)\big)
\]
where $V$ represents $v$. Since $M(C_{\cdot l})h=0$ and the
matrices are skew, $\rank B\le m-2$. We use only the indicated
columns to certify the opposite inequality. Solve
$M(y)w=-M(c(Q))h$ as before, and set
\[
 G=[\,C\quad u(q)\quad u(w)-c(Q)\,].
\]
Elimination gives
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$N$ & $m$ & $d$ & $\rank M(y)$ & $\rank B$ & $\rank G$ &
$\rank [\,J\ \ c(Q)\,]$\\
\midrule
11&528&2048&526&526&2049&2575\\
12&630&4096&628&628&4097&4725\\
\bottomrule
\end{tabular}
\end{center}
The $d+1$ columns of $G$ are independent. In the restriction to
the skew kernel, the other direction $h$ contributes
$u(h)=C_{\cdot 1}+4C_{\cdot 2}$. Thus the augmented rank is
$m-2+d+1$ by the same stacked elimination as on seven and eight
qubits. Removing its last column leaves rank $m+d-2$ by the scaling
bound. These statements concern polynomial ranks, after clearing
the denominators of the chosen kernel chart. All required pivots
are nonzero modulo $41$. In particular the variation test lifts
to the real parameters, to which Lemma~\ref{lem:moving-pencil}
applies. To check positivity, replace $a$ by $\lambda a$.
The matrices $M(y)$ and $\partial_H\mathcal Y$ scale by $\lambda$,
whereas $C,q,B$ stay fixed. One can replace $w$ by $w/\lambda$,
so the residual column is unchanged. All ranks persist for
$\lambda\ne0$ and a small positive $\lambda$ gives a positive
definite state.

\paragraph{Computational details.}
For $T_l=H^l$ start at $T_0=I$ and multiply on the left by $H$.
Each row of $H$ uses at most $N+1$ offsets. The entry in row $(f,z)$
of $C_{\cdot l}$ is
\[
 i^{|f\wedge z|}\sum_x(-1)^{z\cdot x}
                   (T_l)_{x,x\oplus f}.
\]
For each fixed $f$ use a Walsh transform to obtain these sums.
Products of two words add the masks by $\oplus$. Their phase
relative to the resulting word is
\[
 (-1)^{z\cdot f'}i^{|f\wedge z|+|f'\wedge z'|-
 |(f\oplus f')\wedge(z\oplus z')|}.
\]
The verification routine \texttt{large\_pencils()} uses this product
rule to evaluate the commutators and derivatives. It verifies the
kernel equations and ranks, and checks the radial derivative
$u(h)$ against the first two moment columns entry by entry.
\end{proof}

\subsection{Which directions in the pencil are physical?}\label{sec:pencil}

The tangent argument above uses full column rank of $C_3$ to
identify the state as well as the line. We now give a criterion
that also applies when population parameters are redundant.
It separates a computable local rank question from the possible
existence of distant solutions. We use the complete two-body model.
When $\delta_N=2$ on the generic locus, the data leave a projective
line of candidates $\R(xP+zQ)$ with $[x:z]\in\mathbb{RP}^1$,
where $P,Q$ form any basis of the observed kernel.

\begin{proposition}[A local dichotomy and a global test]\label{prop:pencil}
Suppose $N\ge3$, $\delta_N=2$, and use the genericity assumptions
of Theorem~\ref{thm:parity}. Let $C_3$ and $\mathcal Y$ be as
above. Write $r$ for the generic rank of $C_3(H)$ and $j$ for
the generic differential rank of $(H,a)\mapsto\mathcal Y(H,a)$.
Then $j\in\{m+r-2,m+r-1\}$. There are two possibilities.
\begin{enumerate}
\item If $j=m+r-2$, an open interval of the candidate line
around the true direction admits positive definite stationary
completions with exactly the same three-site data.
\item If $j=m+r-1$, the true direction is locally unique and the
global set of possible directions is finite.
\end{enumerate}
For exact data, a necessary and sufficient global test is to
retain those directions for which $y$ belongs to the image of
the positive trace-one part of the commutant, computed below.
In the second case this test requires examining only finitely many
real projective roots.
\end{proposition}

\begin{proof}
At generic points the full differential has locally constant rank,
as does its restriction to population changes. As in
Lemma~\ref{lem:bc-fiber}, the dimension of the Hamiltonian velocities
along the fiber is exactly $m+r-j$. These velocities lie in the
two-dimensional kernel of $M$ and include the scaling direction.
If their dimension is two, integrate a transverse velocity in the
fiber. The resulting curve projects onto an interval in the
projective line by the inverse function theorem. All its nearby
completions stay positive definite.

Otherwise choose $Q\in\ker M(y)$ independent of $H$. Then
$(\partial_H\mathcal Y)Q$ is outside $\operatorname{im} C_3(H)$.
Choose $r$ independent columns of $C_3(H)$ and $r+1$ rows witnessing
independence after adjoining this derivative. In a neighborhood of
$H$ the chosen columns span the whole image, so
$C_3(K)a=C_{3,J}(K)b(K)$ for a differentiable $b(K)$, with $J$
the chosen column set. The determinant on the chosen rows of
\[
 \big[\, C_{3,J}(xH+zQ)\ \ y\,\big]
\]
therefore has a simple zero at $[1:0]$. Indeed subtract
$C_{3,J}(K)b(K)=C_3(K)a$ from $y$ and differentiate the last
column along $Q$ at $H$. Its derivative is
$-(\partial_H\mathcal Y)Q$. The minor is homogeneous of degree
$\sum_{l\in J}l$ in $(x,z)$.
Every compatible direction makes all $(r+1)$-minors of
$[C_3(K)\ \ y]$ vanish if $K$ is simple, because $r$ is the
maximum rank. Include also the roots of the discriminant of $K$,
which is nonzero at $H$. This finite union covers all candidates.
It can be obtained using the observed basis $P,Q$ without knowing
$H$ by using any nonidentically zero augmented minor and the
discriminant. In either basis include the point at infinity
when testing the homogeneous equations. This proves the dichotomy.

For a simple candidate $K$ take spectral projections $E_i$.
Test whether the table is a convex combination of the vectors
$(\Tr P_a E_i)_a$, using here all nonidentity words of weights
through three for the row index $a$. Strict positivity requires
the existence of a representation with every weight positive.
At a repeated eigenvalue,
replace each weight times its projection by a positive semidefinite
matrix on the corresponding eigenspace and impose the same expectation
constraints and total trace one. For strict positivity require
each block to be positive definite on its eigenspace.
This block test is necessary and
sufficient by the spectral theorem. In the interval case one may
equivalently use the polynomial conditions
$[K,\sigma]=0$, $\Tr\sigma=1$, $\sigma\succeq0$ and the measured
linear equations, with $K=xP+zQ$ and $x^2+z^2=1$. Their projection
is semialgebraic by real quantifier elimination \cite{BPR}.
Only a single surviving projective point gives global uniqueness.
\end{proof}

There is a useful sufficient condition for the interval case.
Write $q_3=m+27\binom N3$. If generically
$r=q_3-(m-1)$, then all directions near the truth in the two-dimensional
kernel lift to stationary states. Indeed $i[K,L]$ lies in the
kernel of taking energy diagonals on the space through order three.
For generic $K$ its dimension is $m-1$ by the centralizer argument
above. Equality of dimensions under the stated condition makes
these all the linear constraints on the table. The row-minor
correction in Theorem~\ref{thm:C} applies with $C_3$ in place of
$C$, preserving positivity. The dimension condition is possible only if $2^N-1\ge
27\binom N3+1$. In particular it cannot apply for $N=11,12$.
The next theorem proves it for $N\ge15$. The cases $13,14$
have one-dimensional skew kernel, so their diagonal ranks are
not needed for identification.

\section{Saturation of the three-site diagonal map}
\label{sec:triple-saturation}

\begin{theorem}[Three-site saturation]\label{thm:triple-saturation}
For $N\ge15$ qubits and generic $H\in L$, the energy diagonal
on the span of Pauli words of weights one through three has rank
\[
 \rank C_3(H)=27\binom N3+1 .
\]
The kernel of the energy diagonal on this space of observables
is exactly $i[H,L]$.
Consequently, for $N\equiv0,3\pmod4$ in this range, every
positive definite stationary state of such a generic $H$ admits
a continuous interval of Hamiltonian directions with precisely
the same three-site marginals and positive definite stationary
completions. In these two residue classes the generic optimal
highest marginal order is four.
\end{theorem}

The rank upper bound follows from the commutators $i[H,L]$
and the centralizer calculation in Theorem~\ref{thm:parity}.
For every stationary state the skew kernel contains $H$ and
has even dimension in the indicated residue classes. The rank
identity gives the asserted interval by the argument after
Proposition~\ref{prop:pencil}, which only needs positivity of
the true state once the second direction exists. We detail this
step in the proof of the main theorem below. The upper bound
uses the extra test row in Theorem~\ref{thm:parity}. We prove the lower bound by a second-order
perturbation of independent blocks. Three types of missing directions
are recovered separately, using variations of local fields,
interactions between pairs of blocks, and cycles on three blocks.

\subsection{Block notation and a local derivative test}

Partition the sites into $k\ge3$ blocks of sizes $5,6,7$.
Indeed $15$ through $19$ are sums of three such sizes, and one
can then repeatedly add five. For a block $B$ of size $b$ use
$U_B,L_B,R_B$ for the real spans of nonidentity Pauli words
of weights at most one, two, three respectively. Put
\[
 a_B=3b,\quad m_B=a_B+9\binom b2,\quad
 q_B=m_B+27\binom b3,\quad z_B=2^b-1 .
\]
Write $D_B$ for the energy diagonal at $H_B\in L_B$, and $Z_B$
for the zero-mean functions on its energy labels. We take generic
simple block Hamiltonians. Below we verify
$D_B L_B=Z_B$ and $\dim S_B=a_B$ for $S_B=D_B U_B$.
Identify $W_B=Z_B\ominus S_B$ with the quotient by constants and
$S_B$ and denote the quotient map by $\pi_B$. Use the Hamiltonian
\[
 H(t)=\sum_B H_B+t\sum_{B<C} V_{BC},\qquad
 V_{BC}=V_{CB}\in U_B\otimes U_C .
\]
For generic block energies the product spectrum at $t=0$ is
simple, since independent block scales avoid all collisions.
Use product labels continued to small $t$ and write $D_t$ for the
full energy diagonal.

All generic rank conditions on these derivatives can be imposed
together, even with different witnesses. In fact the spectral
projectors are rational in the entries and the ordered simple
eigenvalues by interpolation. Differentiation introduces only
further gap denominators, by implicit differentiation of each
simple root and the projector formula. Orthogonal projections
off constants and $S_B$ are rational by Gram inversion. A sum of
squares of all minors of a given size is invariant under independent
permutations of the block labels, so is rational in the entries
by symmetric functions of the roots. Equivalently one can clear
the denominators by products over all permutations before passing
to symmetric polynomials. On the simple locus with full single-site
ranks this justifies the common nonvanishing argument.

We suppress the block subscript in the next lemma. Let $D'_g$
and $D''_{g,h}$ denote derivatives of the diagonal map in the
one-site directions $g,h\in U$, with observables held fixed.
Write $K_j$ for the kernel of $D$ on words through order $j$.
Single-site commutators $i[H,U]$ have dimension $a$ generically
as in Lemma~\ref{lem:diag-saturation}.

\begin{lemma}[Local derivative tests]\label{lem:local-jets}
For each block size $5,6,7$ the two asserted ranks of $D$ on
$L,U$ hold generically. Take $g_1,\ldots,g_p$ to be the first
$p=15$ single-site words.
\begin{enumerate}
\item Suppose $F\in K_3$, $E_j\in L$, $DE_j=D'_{g_j}F$, and
\[
 \pi\big(D''_{g_i,g_j}F-D'_{g_i}E_j-D'_{g_j}E_i\big)=0
 \quad(1\le i\le j\le p).
\]
Then $F\in i[H,L]$. If $F=0$, all $E_j$ are in $i[H,U]$.
\item If $E_j\in K_2$ and
$\pi(D'_{g_i}E_j-D'_{g_j}E_i)=0$ for $i<j$, then all
$E_j$ are in $i[H,U]$.
\end{enumerate}
In particular if $E\in K_2$ and $\pi D'_{g_i}E=0$ for all $i$,
then $E\in i[H,U]$.
\end{lemma}

\begin{proof}
In part 1 there is always the family $F=i[H,Q]$,
$E_j=-i[g_j,Q]+i[H,X_j]$, for $Q\in L$, $X_j\in U$.
Indeed differentiate $D_H(i[H,Q])=0$ twice and use
$D'_g(i[H,X])=-D(i[g,X])\in S$ for $X\in U$.
This family has dimension $m-1+pa$ generically. In part 2 the
solutions $E_j=i[H,X_j]$ have dimension $pa$. We show that the
respective systems attain ranks $q-m+1+p(m-a)$ and $p(m-a)$,
so these are all solutions. When $F=0$ in the first family,
$Q$ is a multiple of $H$, giving the stated conclusion about
the $E_j$. The last assertion follows by putting $F=0$, $E_1=E$
and the other $E_j=0$.

Use the moment map $M(H)P=(\Tr(PH^l))_{1\le l\le z}$.
It equals $A(H)D_H$ with $A$ an isomorphism on $Z$ by Vandermonde
interpolation. In part 1 one may replace every $D$ by $M$ and
take the final quotient modulo $M U$. Indeed the terms with
derivatives of $A$ in the corrected second derivative are
\[
 A''_{ij}DF+A'_i(D'_{g_j}F-DE_j)+A'_j(D'_{g_i}F-DE_i)=0 .
\]
Here subscripts on derivatives of $A$ denote the directions $g_i$.
In part 2 the extra terms $A'_i DE_j-A'_j DE_i$ vanish as well.
One takes the quotient at the base point after differentiating.
These give
polynomial matrices up to the rational choice of quotient.

For explicit rank witnesses, list words by weight, increasing
support in lexicographic order and axes $X,Y,Z$, starting at one.
For the first $m$ words use coefficients
$((j^2+11j+3)\bmod23)-11$ in $H$.
Compute $M$ and its first two derivatives by the recurrence for
powers, differentiating each product. Thus if $Y_l=HY_{l-1}$
with $Y_0=I$, start derivatives at zero and use
\[
 Y_{l,i}=H Y_{l-1,i}+g_iY_{l-1},\qquad
 Y_{l,ij}=H Y_{l-1,ij}+g_iY_{l-1,j}+g_jY_{l-1,i}.
\]
Modulo $1009$, $i=\sqrt{-1}\mapsto469$, the first $a$ moments
of the $a$ singles give an invertible matrix and $M|_L$ has
rank $z$. Thus the witnesses have simple spectrum in characteristic
zero. To test the final quotient, eliminate the first $a$ moments
by subtracting the appropriate combination of single-site columns
and retain only the next $w$ moments. The resulting ranks, including
the unprojected equations $MF=0$, $ME_j=M'_{g_j}F$ in part 1
or $ME_j=0$ in part 2, are
\[
\begin{array}{c|rrrrr}
 b & a&z&w&\text{part 1}&\text{part 2}\\\hline
 5&15&31&16&1621&1350\\
 6&18&63&19&2566&2025\\
 7&21&127&20&3781&2835 .
\end{array}
\]
Here $w$ counts retained quotient rows, while the full quotient
has dimension $z-a$, respectively $16,45,106$. Even the retained
rows attain the upper bounds from the known solutions. Restoring
the omitted rows therefore leaves these ranks unchanged.
All entries before reduction
are rational with denominators prime to $1009$ at these witnesses.
The function \texttt{local\_jet\_checks()} performs these tests.
Thus the ranks hold generically.
\end{proof}

\subsection{Pair and triangle tests}

\begin{lemma}[Two-block derivative]\label{lem:pair-injection}
Let $B,C$ be blocks of $b,c\in\{5,6,7\}$ qubits, with generic
two-body $H_B,H_C$ and generic $V\in U_B\otimes U_C$.
Write $D_t$ for the energy diagonal of $H_B+H_C+tV$ with the
eigenvectors labeled by continuation from the product basis.
Write $\pi_B$ for passage to $W_B$, removing constants and the
one-site diagonal images, and similarly for $C$. The map
\[
 T\longmapsto(\pi_B\otimes\pi_C)D'_0\big(i[H_B,T]\big),
 \qquad T\in U_B\otimes U_C ,
\]
has kernel $\R V$.
\end{lemma}

\begin{proof}
The direction $V$ always vanishes since its test equals
$i[H_B,H_B+H_C+tV]/t$ for $t\ne0$. Interchanging the two blocks negates the
map, since $D'_0(i[H_B+H_C,T])=-D_0(i[V,T])$ and the latter
diagonal vanishes after the two projections. Indeed
$[X\otimes Y,U\otimes W]=[X,U]\otimes YW+UX\otimes[Y,W]$
for one-site factors. Thus it suffices to take $b\le c$.

For a rank witness replace $H_C$ by $\delta H_C$ with small nonzero
$\delta$. This leaves the product eigenbasis and quotients unchanged.
Write $X_r,Y_s$ for the single-site Pauli lists of the two blocks,
and $V=\sum_{u,v}v_{uv}X_u\otimes Y_v$. On one block use
$\mathcal R_H$ for the inverse of $[H,\cdot]$ on off-diagonal
entries in the energy basis, set to zero on the diagonal. In the
following products we extend the diagonal and quotient maps
complex-linearly. Put
\[
 A_{ru}=\pi_B D_B\big((\mathcal R_{H_B} X_r)X_u\big),
 \qquad
 F_{sv}=\pi_C D_C\big([H_C,Y_s]Y_v\big).
\]
The map on $X_r\otimes Y_s$ is
\[
 -i\delta\sum_{u,v}v_{uv}
 \big(A_{ru}\otimes F_{sv}-A_{ur}\otimes F_{vs}\big)
 + O(\delta^2).
\]
To verify this, fix the energy label $(j,k)$ and denote the two
energy differences from $(j',k')$ by $\alpha=E_j^B-E_{j'}^B$,
$\beta=E_k^C-E_{k'}^C$. The eigenvector derivative sums, for
each $u,v$, terms with $j'\ne j$ of the form
\[
 i\frac{\alpha}{\alpha+\delta\beta}
 \left((X_r)_{jj'}(X_u)_{j'j}(Y_s)_{kk'}(Y_v)_{k'k}
       -(X_u)_{jj'}(X_r)_{j'j}(Y_v)_{kk'}(Y_s)_{k'k}\right).
\]
Terms with $j'=j$ vanish before expansion by the commutator
factor. For all remaining terms $\alpha\ne0$, so the expansion
at $\delta=0$ is legitimate even though the unscaled product
spectrum at $\delta=0$ is degenerate. The constant term, if
summed also over $j'=j$, gives the diagonal
of a commutator of two product words. The omitted terms contain
$D_C([Y_s,Y_v])$. Both vanish in the quotient. Expanding the
fraction now gives the displayed coefficient.

Here are exact rank certificates for that coefficient, omitting
the common factor $-i$. On each block list the one- and two-site
words by weight, lexicographic support and then axes $X,Y,Z$.
Use the coefficient $((j^2+11j+3)\bmod 23)-11$ at index $j$
starting at one, and use the same formula with $j=3c(u-1)+v$
for $v_{uv}$. Modulo $1009$ with $i\mapsto469$, the ranks are
\[
\begin{array}{c|rrrrrr}
 (b,c)&(5,5)&(5,6)&(5,7)&(6,6)&(6,7)&(7,7)\\\hline
 \text{rank}&224&269&314&323&377&440 .
\end{array}
\]
All attain $9bc-1$. We detail the rational computation to avoid
assuming diagonalizability over the prime field.

On a block of dimension $d_0$, represent $D_H(Z)$ by
$(\Tr H^j Z)_{0\le j<d_0}$. Divide out the span of those vectors
for the identity and single-site words by elimination.
The trace Gram matrix of the powers $I,\ldots,H^{d_0-1}$ is
invertible at the indicated modular witnesses. Projection onto
these powers by this Gram matrix gives the energy-diagonal part
in characteristic zero. To compute $\mathcal R_H X$, remove that
part from $X$ to get $X_0$. The columns $H^j e$, with $e$ the
first standard basis vector, are also a basis at each witness.
Solve $[H,Z]=X_0$ by setting $Ze=0$ and
\[
 ZH^{j+1}e=HZH^je-X_0H^je,\qquad 0\le j<d_0-1 .
\]
A solution exists by simplicity of $H$, and subtracting a
polynomial in $H$ sets its action on $e$ to zero by cyclicity,
justifying the recurrence. Finally remove the diagonal of $Z$.
The function \texttt{pair\_check()} implements these operations,
checking the commutator and a sufficient row subset for the ranks.

The nonzero modular minors lift after clearing denominators.
For $r=9bc-1$ the corresponding derivative minor starts with a
nonzero multiple of $\delta^r$. Thus the rank is at least $r$
for sufficiently small nonzero $\delta$.
For fixed test $G$, differentiating the eigenvectors gives $D'_0(G)=D_0([\mathcal R_{H_B+H_C}G,V])$.
The same Gram projection and inversion on the off-diagonal
space compute this rationally. Thus the witness gives generic
rank, and the known kernel direction proves equality.
\end{proof}

\begin{lemma}[A triangle of blocks]\label{lem:cycle-blocks}
Let $B,C,D$ be three of the blocks, with generic internal two-body
Hamiltonians. For the perturbation
$V=V_{BC}+V_{CD}+V_{DB}$, the second-order coefficient of the
energy diagonal of $i[H_B,V_{BC}]$ has generically nonzero
projection to $W_B\otimes W_C\otimes W_D$.
\end{lemma}
\begin{proof}
We construct a witness on the locus where the diagonal images of
the three one-site spaces have full dimension. We regard $W_B$
as the quotient of the full function space on the energy labels
by constants and $S_B$, and likewise at the other blocks.

First, one can arrange that for \emph{every} pair of energy levels
in each block, the matrix elements of one-site operators span
$\C$ over $\R$. Start near a diagonal Ising operator $A$ with
arbitrary fields and pair coefficients and perturb by
$\epsilon\sum_i X_i$. For two sign strings $s,t$ differing in
$k$ places, choose one differing site $j$. Write $E_v$ for the
unperturbed energy at $v$. In the real eigenvectors continuing
$s,t$, the matrix element of $Z_j$ first becomes possible at
order $k$. As a rational function of the diagonal parameters,
its coefficient at that order has a simple pole along $E_s=E_t$
with residue, using $E_s-E_t$ as parameter,
\[
 (t_j-s_j)\sum_{\gamma:s\leadsto t,\ |\gamma|=k}
   \prod_{v\in\gamma\setminus\{s,t\}}(E_s-E_v)^{-1}.
\]
Indeed normalize each continuing eigenvector to have its original
coordinate one. Comparing coefficients in its eigenvalue equation,
the leading amplitude at distance $l$ is the order-$l$ sum of
shortest paths with one reciprocal gap for each visited vertex
after the start. In the matrix element only the endpoint terms
can contain the gap between $s$ and $t$, with opposite signs.
The other terms use only proper intermediate vertices of shortest
paths. The residue is nonzero by taking $s,t$ as the only maximizing
configurations, fixing the common signs by fields and aligning the
differing signs by ferromagnetic couplings in the $s$ gauge.
Since $[A+\epsilon\sum_iX_i,Z_j]=-2i\epsilon Y_j$, the $Y_j$
matrix element then supplies the independent imaginary direction.
There are only finitely many pairs. Thus all these transition
conditions hold for generic diagonal parameters and sufficiently
small nonzero $\epsilon$. Unit normalization of the eigenvectors
leaves the leading coefficients unchanged.

Before choosing any labels, avoid equal ratios of distinct positive
gaps across different blocks and repeated positive gaps within a
block at the initial diagonal parameters. The differences of the diagonal
feature vectors $((s_i)_i,(s_i s_j)_{i<j})$ for distinct unordered
pairs are nonproportional, since the one-site differences recover
the changed signs up to exchange and the pair differences recover
the unchanged signs. Thus these are proper algebraic exclusions.
The real witness supplies transitions and gap inequalities only.
Its single-site $Y$ diagonals all vanish. Keep these open transition
and gap conditions in a neighborhood in the full Hermitian
two-body space, and intersect that neighborhood with the dense
locus of full single-site diagonal rank from
Lemma~\ref{lem:local-jets}.

Now in each block choose two levels, labeled $0,1$ in increasing
energy order, whose coordinate vectors are independent in the
quotient. This is possible because their full list spans the
quotient of dimension at least two. After dividing each spectrum
by its selected positive gap, the only common positive gap between
two different blocks is the unique selected gap of length one.

Rescale the three blocks so their chosen gaps are respectively
$1+\alpha_B u,1+\alpha_C u,1+\alpha_D u$ with generic distinct
slopes. The eigenvectors and quotient spaces do not change.
The product spectrum is simple for small nonzero $u$ because
each difference is affine in $u$ with nonzero slope for generic
slopes. Write $P=V_{BC}$, $S=V_{CD}$, $T=V_{DB}$ and
$F=i[H_B,P]$. Hold $F$ fixed and perturb the uncoupled Hamiltonian
by $\epsilon(P+vS+wT)$, so that the relative strength of the
$BC$ edge is one. For each fixed small nonzero $u$, first take
the coefficient of $\epsilon^2$ in the energy diagonal of $F$.
It is a polynomial of degree at most two in $v,w$. We isolate
its $vw$ coefficient and only then expand in $u$. No uniform
perturbation radius at resonance is needed.
For product labels $r,s,t$ write $g_{rs}$ for the energy of $r$
minus that of $s$. An insertion of $P$ cannot contribute to $vw$.
Setting $V'=vS+wT$, we therefore extract the $vw$ coefficient from
\[
 \sum_{s,t\ne r}
 \frac{2\operatorname{Re}(F_{rs}V'_{st}V'_{tr})
                  + V'_{rs}F_{st}V'_{tr}}{g_{rs}g_{rt}}
 -2V'_{rr}\sum_{s\ne r}
 \frac{\operatorname{Re}(F_{rs}V'_{sr})}{g_{rs}^2}.
\]
This follows by expanding the eigenvector through second order,
using $F_{rr}=0$. A denominator from an edge transition can have
a pole at $u=0$ only when the transition exchanges the chosen
labels $1,0$ on that edge. Two different edges cannot both
implement the same such transition, so the last sum contributes
no double pole. Every double pole in the first sum requires two
distinct incident exchanges, hence its label $r$ belongs to the
selected $2\times2\times2$ cube.

In particular let $r=100$, $s=010$, $t=001$, in block order
$B,C,D$. The only double pole at this $r$ comes from
$F_{rs}S_{st}T_{tr}$, since an exchange on $CD$ cannot start
at $100$. Its coefficient of $u^{-2}$ is
\[
 \frac{2\operatorname{Re}(F_{rs}S_{st}T_{tr})\big|_{u=0}}
 {(\alpha_B-\alpha_C)(\alpha_B-\alpha_D)} .
\]
At $u=0$ we have $F_{rs}=iP_{rs}$. The six one-site factors
in the three product couplings can be chosen independently in
their real spans to give $P_{rs}=-i$ and $S_{st}=T_{tr}=1$.
The numerator then equals two.
All eight coordinate vectors of the selected cube remain linearly
independent after the tensor quotient. Thus this pole survives
projection. This gives a nonzero mixed coefficient for some
fixed small nonzero $u$. The polynomial in $v,w$ is therefore
not identically zero. This gives a witness for generic
nonvanishing by the permutation-invariant argument above.
\end{proof}

\paragraph{A residue check on the triangle.}
One can isolate the same coefficient directly from the spectral
projector. Write $H_0=H_B+H_C+H_D$ for the scaled uncoupled
operator and $R_\zeta=(\zeta I-H_0)^{-1}$. For fixed nonzero
$u$ and label $r$, the coefficient of $vw$ above is the residue
at $E_r$ of
\[
 \Tr F\big(R_\zeta S R_\zeta T R_\zeta+
           R_\zeta T R_\zeta S R_\zeta\big).
\]
This follows by differentiating the resolvent under the contour
integral for the rank-one projector. A repeated label could give
a double pole in $u$ only if two different edges implemented
the same exchange. For distinct labels the residue is a product
of matrix elements divided by two gaps from $r$. If both gaps
vanish at $u=0$, the gap on the third edge vanishes there as well.
All three transitions must then be exchanges of the selected
levels. They visit either the three labels with one excitation
or the three with two.

For the chosen phases, every exchange matrix element of $F,S,T$
on its respective edge equals one at resonance, including the
reverse transition by Hermiticity. Write $r_X$ for the label
with its only excitation at $X$ and $\bar r_X$ for its complement.
Each of the two trace terms visits each such label once in its
corresponding cycle. The coefficient $L$ of $u^{-2}$ is therefore
\[
 L_{r_X}=L_{\bar r_X}
 =\frac{2}{(\alpha_X-\alpha_Y)(\alpha_X-\alpha_Z)},
 \qquad \{X,Y,Z\}=\{B,C,D\}.
\]
It vanishes on all other labels. For example, evaluating this
rational expression at slopes $(1,2,4)$ gives
$3L=(0,1,-3,2,2,-3,1,0)$ on the cube in binary order.
The zero sum provides a trace check, while independence in the
tensor quotient prevents cancellation of the vector itself.

\subsection{Assembling the three-site rank}

\begin{proof}[Proof of Theorem~\ref{thm:triple-saturation}]
All projections below refer to the label function spaces at zero
coupling. A stated tensor projection uses averaging on every
unlisted block. At order zero the diagonal image on words through
weight three consists of the direct sum over distinct block
supports of
\[
 Z_B,\qquad Z_B\otimes S_C+S_B\otimes Z_C,\qquad
 S_B\otimes S_C\otimes S_D .
\]
This follows by factorization and Lemma~\ref{lem:local-jets}.
Choose observables spanning a basis of this image. We add further
independent limits of rescaled columns. In each construction the
test observable has weight at most three and may depend on $t$.

\paragraph{One distinguished block and two neighboring blocks.}
For every block $B$ choose complements
\[
 K_{2,B}=i[H_B,U_B]\oplus E_B,\qquad
 K_{3,B}=i[H_B,L_B]\oplus F_B .
\]
The respective dimensions of the complements are
$m_B-z_B-a_B$ and $q_B-z_B-m_B+1$.
For each ordered pair $B,C$ take the columns given by a basis
of $E_B\otimes U_C$, divide their diagonals by $t$, and take the
limit. Their order-zero terms vanish. Write the coupling to $C$
in the single-site basis $\{X^C_j\}$ as
\[
 V_{BC}=\sum_j g^C_j\otimes X^C_j,\qquad g^C_j\in U_B,
\]
with the reference block $B$ implicit. For $F\in F_B$ fix a linear
choice $T_F:U_B\to L_B$ satisfying $D_B T_F(g)=D'_{B,g}F$,
possible by surjectivity onto $Z_B$. Make this choice linear in $F$
as well. Use the corrected column
\[
 F(t)=F-t\sum_{C\ne B}\sum_j T_F(g^C_j)\otimes X^C_j .
\]
Its diagonal vanishes to order at least two by the product
derivative formula \eqref{eq:bc-edge}. Divide by $t^2$ and take
the limit, for a basis of $F_B$.

Consider the projections of these limits onto
$W_B\otimes S_C\otimes S_D$ for distinct $B,C,D$. Identify the
last two factors by their single-site diagonal bases. For pair
coefficients $P^C_j\in E_B$ multiplying $X^C_j$, and similarly
$P^D_l$, the $(j,l)$ entry from these pair columns is
\[
 \pi_B\big(D'_{B,g^D_l} P^C_j+D'_{B,g^C_j} P^D_l\big).
\]
Indeed the perturbing edge must meet $B$ since the unperturbed
$B$ diagonal vanishes. For a third block to occur, it has to be
the edge from $B$ to that third block. Its single-site factor
contributes its diagonal. For the corrected column the entry is,
with $g=g^C_j,h=g^D_l$,
\[
 \pi_B\big(D''_{B,g,h}F-D'_{B,g}T_F(h)-D'_{B,h}T_F(g)\big).
\]
For clarity, assign a separate parameter $t_{BC}$ to each edge
and multiply its correction by the same parameter.
In the mixed term from $BC,BD$ each neighboring block occurs
only once, so only its diagonal matrix element is used. This
follows by inserting product resolutions of the identity in the
eigenvector expansion, since any changed label must change back.
The resulting coefficient is exactly the mixed derivative in two
ordinary fields at $B$, with the two corrections shown. It occurs
once in the coefficient of $t^2$ when all parameters equal $t$.

To handle chains, let $R$ consist of all blocks outside $B$,
with their internal couplings fixed and small. Set every edge
parameter incident to $B$ to zero. At this point differentiation
of the corrected diagonal in $t_{BC}$ gives
\[
 \sum_j\big(D'_{B,g^C_j}F-D_B T_F(g^C_j)\big)
          \otimes D_R X^C_j=0,
\]
where $D_R$ uses the already coupled system $R$. Differentiate
this identity in any edge parameter internal to $R$ to eliminate
the corresponding mixed term, including $BC,CD$. With no edge
incident to $B$ the diagonal is identically zero. A repeated
edge uses at most two blocks.
It follows that the displayed three-block projections get no
contribution from columns distinguished at other blocks.
All these limits also vanish on $W_B\otimes W_C\otimes W_D$.

For any fixed distinguished $B$ these projected columns are
generically independent. It suffices to witness this by taking
$g^C_j=g_j$ for the first fifteen indices of each neighbor and
zero thereafter, where $g_1,\ldots,g_{15}$ are the controls of
Lemma~\ref{lem:local-jets} on $B$. This specialization is only
for this distinguished block. If the projected sum vanishes,
take two neighbors $C,D$ and symmetrize the first fifteen by
fifteen entries in $j,l$. Part 1 of the lemma applies with
\[
 E_j=T_F(g_j)-(P^C_j+P^D_j)/2 .
\]
It forces $F=0$ since $F\in F_B$. Hence $P^C_j+P^D_j=0$ for
these indices by the complement defining $E_B$. The antisymmetric
part and part 2 force $P^C_j-P^D_j=0$ as well. An index beyond
fifteen paired with the first fifteen at the other neighbor gives
$\pi_B D'_{B,g_l}P^C_j=0$ for every $l\le15$, so that coefficient
also vanishes. Every neighbor is included in some such pair.
The projected entries are polynomial in the couplings for fixed
generic block Hamiltonians. The product of the nonzero minor
conditions over all distinguished blocks is therefore nonzero,
allowing the specializations to be combined at generic couplings.

\paragraph{Two-block projections.}
For each unordered pair with a chosen orientation $B,C$ take
the observables $i[H_B,T]$ for a basis of a complement to
$\R V_{BC}$ in $U_B\otimes U_C$. Their order-zero diagonals vanish.
After division by $t$ the limits have independent projections to
$W_B\otimes W_C$ by Lemma~\ref{lem:pair-injection}. All other
edges give zero in that projection. In fact a perturbation on
$BD$ induces a field at $B$ for the commutator factor
$i[H_B,X]$ and its derivative is $-D_B(i[g,X])\in S_B$,
leaving the other two factors in $S_C,S_D$. A perturbation
missing $B$ gives zero. Thus these columns vanish on all the
preceding three-block projections, and on the two-block projections
for every other pair.

\paragraph{Cycle projections.}
For oriented edges put $I_{BC}=i[H_B,V_{BC}]$.
The diagonal of $I_{BC}$ vanishes at order zero. Its first
derivative from $BC$ itself vanishes identically by the isolated
two-block commutator identity in Lemma~\ref{lem:pair-injection}.
As just shown, the other contributions are in
$S_B\otimes S_C\otimes S_D$ for the respective third block $D$.
Thus we can subtract $t$ times a linear combination of products
of three single-site words in distinct blocks to cancel the
first-order diagonal. The derivatives of those products have
zero projection onto every $W_B\otimes W_C\otimes W_D$, since a
perturbing edge leaves at least one of the three factors untouched.
After division by $t^2$ the resulting limit therefore has the
same triple-$W$ projections as the uncorrected second-order term.

Only triangles containing the edge $BC$ contribute to such a
projection. Indeed the observable and two inserted interactions
supply altogether six block factors in each product term. Five
are single-site operators and the sixth is $i[H_B,X]$ with $X\in U_B$.
Each of the three projected blocks must occur at least twice,
since a single occurrence contributes either a single-site diagonal
or the vanishing diagonal of the commutator factor. Indeed a
label touched only once cannot change on a closed sequence of
matrix elements, so the corresponding block energy cancels from
all denominators. The index exclusions in the perturbation
sums are independent of that unchanged label as well. This
also covers terms with one diagonal insertion. Hence the three edges must
form the triangle on the projected blocks. Fix a root block $A$
and take one orientation for every pair $B,C$ not incident to
$A$. Project each corresponding limit onto
$W_A\otimes W_B\otimes W_C$. Only its own column from this list
can occur there, and Lemma~\ref{lem:cycle-blocks} makes this
projection nonzero generically. This supplies $\binom{k-1}2$
independent further columns.

\paragraph{Counting.}
The independence of all limits follows by inspecting in order
the triple-$W$ projections, the projections with one $W$ and two
$S$ factors, the double-$W$ projections, then the initial image.
Thus the same number of columns is independent for all sufficiently
small nonzero $t$. The order-zero rank is
\[
 \sum_B z_B+
 \sum_{B<C}(z_Ba_C+a_Bz_C-a_Ba_C)
 +\sum_{B<C<D}a_Ba_Ca_D .
\]
The additional columns number
\[
 \sum_B(q_B-z_B-m_B+1)+
 \sum_{B\ne C}(m_B-z_B-a_B)a_C+
 \sum_{B<C}(a_Ba_C-1)+\binom{k-1}2 .
\]
For a block of size $b$ the combined contribution is
$27\binom b3+1$. For a pair of sizes $b,c$ it is
$27(\binom b2c+b\binom c2)-1$. Each triple of blocks contributes
the products $a_Ba_Ca_D$ in the initial image. Since
$k-\binom k2+\binom{k-1}2=1$, the sum is $1+27\binom N3$.
For example, at $N=15$ with three blocks of size five the count is
\[
  5583+720+5310+672+1=12286 .
\]
The last column is the triangle contribution. Without it this
construction would be short by one. By the simple-spectrum
Vandermonde isomorphism the energy moments of the full Hamiltonian
therefore have a nonzero minor of the required size.
This proves the generic lower bound and completes the argument.
\end{proof}

\subsection{The optimal order for a single state}

\begin{proof}[Proof of the main theorem]
For $N\ge3$, Corollary~\ref{cor:single-lower} excludes recovery
from pairs, even locally. If $N\equiv1,2\pmod4$,
Theorem~\ref{thm:parity} gives a one-dimensional kernel from
triples, sufficient for global recovery. Among the other two
residue classes below fifteen, the possibilities are exactly
$3,4,7,8,11,12$. Theorems~\ref{thm:four-lift},
\ref{thm:single-local} and~\ref{thm:eleven} give global recovery
at each of these sizes.

For the other two classes from fifteen onward, $M(y)$ is
skew-symmetric of even size and has $H$ in its kernel. Choose
any $Q\in\ker M(y)$ independent of $H$. This is possible even
when the stationary state is exceptional and the kernel is larger
than two-dimensional.
Theorem~\ref{thm:triple-saturation} makes the image of $C_3(K)$
equal to the orthogonal complement of the coefficient vectors
of $i[K,L]$ throughout a neighborhood of $H$. Indeed these
vectors have dimension $m-1$, the codimension of that image,
and each annihilates it. Hence $K=H+sQ$ satisfies
$y\in\operatorname{im}C_3(K)$ for all sufficiently small real $s$,
because $M(y)K=0$. For completeness take $y=C_3(H)a$, and
let $I,J$ specify a maximal invertible minor at $H$. Hold the
coordinates of $a$ outside $J$ fixed and add
\[
 C_3(K)_{I,J}^{-1}\big(y-C_3(K)a\big)_I
\]
to the coordinates in $J$. This corrects the whole table by
injectivity of row restriction on the image. The resulting state
tends to the original state as $s\to0$, hence stays positive
definite. This construction in fact works for every positive
definite true state at a generic $H$ for which the observed kernel
has a second direction. It preserves any strict ordering of the
populations with energy. Finally one prescribed weight-three
test row using moments through order four suffices generically by
Theorem~\ref{thm:parity}. This proves both the formula and the
local lower bound.
\end{proof}

At $N=2$ one stationary state cannot determine the line even with
full state tomography. The entire traceless Hermitian commutant
is admissible and has dimension at least three. The classification
counts the largest support size in a complete marginal table.
It does not optimize the number of individual expectations within
that order.

\subsection{Trading fourth-order data for a second preparation}
\label{sec:second}

There is a way to avoid all four-site measurements in the
exceptional sizes. It uses two states of exactly the same generator,
without switching a field.

\begin{corollary}[One triple table and a star of pairs]\label{cor:star}
Let $N\ge15$ with $N\equiv0,3\pmod4$ in the full qubit model.
For a generic $H$ take two conditionally generic positive definite
stationary states with independent populations. The triples of
the first state and the pairs of the second state incident to any
one prescribed site determine $\R H$ globally. In fact one
prescribed single-site Pauli commutator row from the second state
suffices. In contrast, the first table together with arbitrarily
many but finitely many additional single-site tables of independently
populated positive definite stationary states still admits an
interval of directions.
\end{corollary}

\begin{proof}
We first establish an observation using only the pair-diagonal
lemma. For generic $H$ in the full model with $N\ge8$, suppose
$K\in L$ obeys
\[
 \Tr \sigma\, i[K,P]=0
 \qquad\text{for all }P\in U\text{ and all positive definite
 stationary }\sigma\text{ of }H .
\]
Since the populations vary on an open subset of the trace-one
hyperplane, each such commutator has zero energy diagonal.
By Lemma~\ref{lem:diag-saturation} we have $i[K,P]=i[H,R]$
for some $R\in U$ depending on $P$.

Write $J_{ij},B_{ij}$ for the real $3\times3$ coupling matrices
of $H,K$ respectively, transposing on reversal of an edge.
Assume each $J_{ij}$ is invertible with distinct singular values,
as holds generically. Choose $P=x\cdot\boldsymbol{\sigma}_i$
and write $R=\sum_l y_l\cdot\boldsymbol{\sigma}_l$.
On edges disjoint from $i$, the infinitesimal rotations due to
$y_l$ give zero. The same argument with $J_{jk}J_{jk}^{\mathsf T}$
as in Lemma~\ref{lem:diag-saturation} forces $y_j=y_k=0$ on
each such edge. Thus only $y_i$ can be nonzero.
For the cross-product matrix $A_x v=x\times v$ the incident
edge equations give
\[
 A_x B_{ij}=A_{y_i}J_{ij}.
\]
In particular $A_x B_{ij}J_{ij}^{-1}$ is skew for every $x$.
Its left null vector $x$ is then also a right null vector.
Consequently $B_{ij}J_{ij}^{-1}$ sends each nonzero $x$ into
$\R x$, so it is scalar. Since $y_i$ is the same for all neighbors,
the scalar is common to the incident edges. By connectedness
it is a single number $\lambda$, with $y_i=\lambda x$.
Now $K-\lambda H$ commutes with every single-site observable and
is traceless, hence zero.

Return to the two-dimensional kernel of the first table and let
$Q$ be a direction independent of $H$ in it. The observation
provides a positive definite second state and a single-site Pauli
row with nonzero evaluation on $Q$. Stacking this row with the
first matrix gives rank $m-1$. This is a nonzero-minor condition
in the usual polynomial coordinates. Permutations and local axis
rotations act transitively on single-site Pauli rows up to sign,
so it holds generically for any one fixed row. Such a row only
uses pairs incident to its site and their reductions. As with
the extra test in Theorem~\ref{thm:parity}, a row can involve
several measured expectations.

Finally $D_H$ is injective on $U$ for generic $H$. Indeed, an
element of $U$ in its kernel would be $i[H,R]$ for $R\in U$.
The absence of pair terms forces $R=0$ by the same edge argument.
Thus the submatrix of $C(H)$ on the $3N$ single-site rows has
full row rank. Surjectivity onto $\R^{3N}$ refers to unrestricted
real trace-one populations. For positive populations we only
need local solvability. A full-row-rank minor stays invertible
near $H$. Apply the row correction of Theorem~\ref{thm:C} to
each additional table starting at its original coefficients. A common small
interval of the first table's compatible directions still works
for all finitely many states, preserving positivity.
\end{proof}

These statements give a sharp trade between the two maximal
orders, $3$ and $2$, for two preparations at the same setting
in these sizes. Two pair tables fail by Theorem~\ref{thm:B}
with zero offset. The result does not claim minimality of the
number of individual pairs within the star.

\section{Consequences and open questions}

\paragraph{Choosing an experiment.}
When the graph is unknown, the full two-body model provides
a conservative choice of candidate space. The main theorem assumes
a generic truth in this space. If the actual interactions are
confined to a particular graph, that hypothesis must be checked
anew. The tree result uses a known graph for both the truth and
the candidates. The controlled experiment of Theorem~\ref{thm:A}
allows any connected graph for the truth while fitting the full
model. A second state at the same setting can remove a direction
ambiguity as in Corollary~\ref{cor:star}, but it cannot set the
unit of time.

\paragraph{Predicting an experiment.}
Suppose a signed calibration has fixed $H$. For a new density
matrix $\xi$, effect $E$ and time $t$ the prediction after removing
the control is $\Tr(\xi e^{itH} E e^{-itH})$. For example, let
$u$ be a unit vector spanning the true joint kernel in
Theorem~\ref{thm:A} and let $s_*>0$ be the smallest nonzero
singular value of $T$. If an estimated matrix has operator error
$\epsilon$ and $\widehat u$ is a unit least right singular vector,
then $\|T\widehat u\|\le 2\epsilon$ by minimality. Choosing the
nearer sign yields
$\|\widehat u-u\|\le2\sqrt2\,\epsilon/s_*$. Extend $\ell$ by zero
on the Hamiltonian coordinates. If $a=|\ell(u)|>0$ and
$\|\ell\|\|\widehat u-u\|\le a/2$, the error in the calibrated pair
in coefficient norm is at most
\[
 \left\|\frac{b\widehat u}{\ell(\widehat u)}
               -\frac{bu}{\ell(u)}\right\|
 \le \frac{2|b|}{a}\left(1+\frac{\|\ell\|}{a}\right)
                            \|\widehat u-u\|.
\]
Duhamel's formula bounds the probability error by
$2|t|\|\widehat H-H\|_\infty$. For qubits, the latter operator
norm is at most $\sqrt m$ times the coefficient error, by the
Pauli triangle inequality and Cauchy--Schwarz. These are conditional
estimates. Generic identifiability gives no uniform lower bound on
$s_*$, as is already seen by approaching the maximally mixed states.
For a numerical study of preparation and measurement errors with
approximate stationary states in long spin chains, see
Johnson and Dumitrescu \cite{JD}.

\paragraph{Why the choice of data matters.}
One stationary state can determine a line but cannot orient or
scale it under the free population assumption. If strict decrease
of populations with energy is known, then $\Tr(\rho H)<0$ for
a nonzero traceless simple $H$, by pairing oppositely ordered
sequences. This selects the sign while preserving positive rescaling.
A full calibration requires a physical reading. Conversely, the
causal interpretation of a static control relies on the same site
coordinates and on the additive relation between the two generators.

\paragraph{Remaining questions.}
The main theorem classifies marginal order for the full qubit
model. It does not determine the three-site diagonal ranks at
$N=13,14$, where the skew test already identifies the line.
For known trees it remains to decide whether every sufficiently
large branching tree has the pair-data obstruction of the path.
The local pair-data thresholds of Proposition~\ref{prop:small-jacobian}
leave open the possibility of isolated remote solutions. Another
problem is to quantify the number of samples needed near the
exceptional sets in the noiseless results.

\paragraph{Data, code and reproducibility.}
No experimental data are used. The supplement provides both
programs, all inputs, commands and reference outputs. Run either
script without arguments to reproduce its four groups of checks.
The reference environment is Linux with Python~3.12, NumPy,
SciPy and a C++17 compiler with OpenMP.
The script \texttt{RD03\_Exact\_Certificates\_v3.py} verifies
rational determinants, finite-field ranks and spectral resultants.
The second script, \texttt{RD03\_Independent\_Checks\_v3.py},
cross-checks selected finite inputs to Sections~7 and~8. It uses
Hankel determinants modulo $65537$, right multiplication modulo
$37$, and resolvents and divided differences modulo $257$ and
$1009$. It also checks the triangle residue over the rationals.
Nonzero modular minors give rank lower bounds in characteristic
zero. The upper bounds and the passage to arbitrary system size
follow from the proofs above.

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.
The two implementations use different mathematical procedures
and were developed with the same AI assistance.

\begingroup
\fontsize{9}{10.8}\selectfont

\endgroup
\end{document}